\documentclass{article} 
\usepackage{iclr2027_conference,times}
\def\iclrfinalcopy{\iclrfinaltrue}

\usepackage{amsmath,amsfonts,bm}

\def\eqref#1{equation~\ref{#1}}

\def\1{\bm{1}}

\def\vs{{\bm{s}}}

\DeclareMathAlphabet{\mathsfit}{\encodingdefault}{\sfdefault}{m}{sl}
\SetMathAlphabet{\mathsfit}{bold}{\encodingdefault}{\sfdefault}{bx}{n}

\usepackage{hyperref}
\usepackage{url}
\usepackage{graphicx}
\usepackage{wrapfig}
\usepackage{needspace}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta,calc}

\AddToHook{env/table/begin}{}

\newif\ifshowcomments
\showcommentstrue

\title{Automated Conjecturing: \\ Generation, Selection and Evaluation}

\author{
  \textbf{Ayush Agrawal$^{1,2,3\dagger}$, Vedant Shah$^{1,2}$,
  Navin Goyal$^{3*}$, Ankit Anand$^{1,4*}$, Aaron Courville$^{1,2*}$} \\[0.4em]
  {\small $^1$MILA - Quebec AI Institute,\quad $^2$Universit\'e de Montr\'eal,\quad
  $^3$Microsoft Research,\quad $^4$McGill University} \\[0.4em]
  {\small $^*$Equal advising.\quad $^\dagger$Correspondence to Ayush Agrawal:
  \hypersetup{hidelinks}\href{mailto:ayushagrawal1801@gmail.com}{ayushagrawal1801@gmail.com}}
}

\iclrfinalcopy
\begin{document}

\maketitle
\lhead{Preprint}

\begin{abstract}
Deciding which conjectures are worth proving is a crucial part of mathematical discovery, and a system that learns mathematics from its axioms alone must make that decision without human guidance. Self-play provers such as Minimo learn a conjecturer alongside the prover and reward it for producing hard conjectures, but a conjecture that is harder to prove is not necessarily more useful for improving a prover: the learned conjecturer drifts toward long, artificial statements. We study conjecturing in a controlled, single-round setting in the Peano formal environment, across propositional logic, abelian groups, and natural-number multiplication, evaluating a set of conjectures by how much a fixed prover improves on held-out theorems after training on their proofs. We show that a far simpler generator does better: making small structural edits to statements the prover already knows yields conjectures that, at an equal training budget and under best-first search, improve the prover by 6 to 13 percentage points more than Minimo's learned conjectures. The gain holds even when conjectures are drawn at random from the generated pool. In contrast to the common practice of selecting the most difficult statements, we also propose Hard Neighbours (HN), a score that favors conjectures whose proof difficulty grows disproportionately relative to their structural distance from easier reference statements; HN gives the largest selection gains in propositional logic, but no selection method is best in every domain. In the current setting, how conjectures are generated matters more than how they are selected, and structural perturbation is the baseline that future conjecturers should be measured against. Apart from improvements in proving ability, we also study other attributes of generated proofs: the amount of search required and the length of the proofs. 

\end{abstract}

\section{Introduction}
\label{sec:introduction}

AI systems have advanced rapidly at the frontiers of mathematics, with recent developments
including OpenAI's announcement of a proposed solution to the
Navier-Stokes Millennium Prize problem~\citep{openai-finite-time-blowup}. However, mathematical discovery is not only about proving open problems; it is also
about posing new ones. Therefore, autonomous mathematical
discovery requires systems that can generate conjectures worth working on.

Conjecturing is a crucial part of mathematical discovery: Fermat's last theorem, the Riemann hypothesis, and Goldbach's conjecture each began as a judgment that a statement was worth pursuing, and shaped mathematics long before any proof appeared. A system that learns mathematics from its axioms alone must make such judgments itself, proposing statements and deciding which are worth the effort of proving; this is what separates a prover from a discoverer. Formal mathematics is the right test bed for this capability, because every statement and proof can be checked mechanically, so progress is measurable without human judgment in the loop.

Recent self-play systems learn to conjecture and prove together, using the prover's performance to guide subsequent conjecture generation~\citep{poesia2024minimo,dong2025stpselfplayllmtheorem}. Their objective is to
generate statements that are hard but still provable for the current prover. As the prover improves, the conjecturer is encouraged to propose increasingly harder problems. However, this
objective leads to undesirable outcomes. Minimo~\citep{poesia2024minimo}, one of such setups, mentions that conjecturer collapses into making longer and more complicated statements with almost no mathematical value. Similarly, STP~\citep{dong2025stpselfplayllmtheorem} reports mode collapse toward algebraic manipulations and introduces both a diversity mechanism and a
filter against artificially complicated goals. These observations expose
a limitation of difficulty as a selection signal: making a statement
harder for a prover does not necessarily make it more useful or interesting.

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  node distance=12mm,
  stage/.style={draw=black!70, fill=blue!4, rounded corners=2pt,
    align=center, font=\small, inner sep=5pt, minimum height=11mm},
  qlabel/.style={font=\small\bfseries, align=center},
  vary/.style={font=\scriptsize, align=center, text=black!75},
  finding/.style={font=\scriptsize\itshape, align=center, text=blue!45!black},
  arr/.style={-{Stealth[length=2.2mm]}, thick, black!70},
]
  \node[stage] (seeds) {Known statements\\[-1pt]{\scriptsize (domain axioms)}};
  \node[stage, right=of seeds] (pool) {Candidate pool\\[-1pt]{\scriptsize proved in Peano}};
  \node[stage, right=of pool] (train) {Training proofs\\[-1pt]{\scriptsize matched example budget}};
  \node[stage, right=of train] (eval) {Prover\\[-1pt]improvement};
  \draw[arr] (seeds) -- (pool);
  \draw[arr] (pool) -- (train);
  \draw[arr] (train) -- (eval);

  \node[qlabel, above=1.5mm of $(seeds.north east)!0.5!(pool.north west)$] {1.~Generation};
  \node[qlabel, above=1.5mm of $(pool.north east)!0.5!(train.north west)$] {2.~Selection};
  \node[qlabel, above=1.5mm of $(train.north east)!0.5!(eval.north west)$] {3.~Evaluation};

  \node[vary, below=5mm of $(seeds.south east)!0.5!(pool.south west)$] (v1)
    {structural perturbations\\vs.\ learned conjecturer};
  \node[vary, below=5mm of $(pool.south east)!0.5!(train.south west)$] (v2)
    {Hard Neighbours vs.\ random,\\hardness, length heuristics};
  \node[vary, below=5mm of $(train.south east)!0.5!(eval.south west)$] (v3)
    {BFS \& rollouts over graded benchmarks};

  \node[vary, left=2mm of v1.west, anchor=east, text=black!55] {\emph{we compare:}};
\end{tikzpicture}}
\caption{The three design decisions in an automated conjecturing pipeline.}
\vspace{-13pt}
\label{fig:overview}
\end{figure}

Consider a scenario where a high-school student has learned that $x^2-1=(x-1)(x+1)$.
What should they practice next in order to improve their understanding of the area? One could ask them to factor
$4x^2-4$, which repeats the same identity with a constant factor,
or $x^3-1$, which introduces a different factorization. Once they have practiced, how would one know whether the student has made progress? This presents three separate decisions. First, one must produce
candidate exercises. Second, one must choose which exercises to assign. Third, one must assess whether practicing them helped the
student solve other problems. We work in a theorem proving setup where our prover faces the same questions: where should its conjectures come from, out of them, which should it
learn from, and how to measure its progress?

This motivates examining the three design choices for automated conjecturing: how candidate statements are \emph{generated}, which of them are \emph{selected} for the prover to learn from, and how we \emph{evaluate} the progress (Figure~\ref{fig:overview}). When generation and selection change together
within a training loop, improvements in prover performance do not reveal
which component was responsible. Conversely, increasing conjecture
difficulty does not establish that the resulting training data is better for improving the prover.
We therefore compare candidate sources and selection methods within
a fixed pool, with base prover’s improvement as our primary method of evaluation.

We work in a small, controlled setting: the Peano formal theorem proving
environment~\citep{poesia2023peano}, which enumerates legal actions at each
proof state. Within this environment,  we explore three distinct domains: propositional logic, natural-number multiplication,
and abelian groups. Each training comparison starts from the same randomly initialized
25M parameter transformer model~\citep{vaswani2017attention} (acting as a prover) and uses a single round of selection and finetuning. Our primary criterion is prover’s improvement on difficulty-graded
benchmarks after training on the selected proof traces, with
matched training data samples. We evaluate using policy-guided
best-first search (BFS) and policy rollouts, neither requiring a separately
trained value function. This scale allows us to vary the design choices, and inspect generated statements and proofs.

Our candidate generator and selection score share a motivation: small changes to a
known statement can produce a substantially more difficult candidates that could be of interest. For example, 
replacing one occurrence of $A$ by $B$ in the intuitionistically provable
$((A\to A)\to A)\to A$ yields Peirce's law, $((A\to B)\to A)\to A$,
which can be proven only in classical logic. The statement ``every even integer greater than two is the sum of two positive integers'' is trivial. Replace ``positive integers''
with ``prime numbers'', and we obtain Goldbach's conjecture: a small change turns a trivial observation into a much harder and genuinely interesting mathematical statement. Since the candidates are closer to the known statements, they are more likely to be hard for interesting reasons.
These examples motivate both our generator and our selection score. We
generate candidates by \emph{structural perturbation}, editing the
abstract syntax tree of a known statement, so that every
candidate is a small edit away from something already proved (see Figure~\ref{fig:perturbation}). We then
select the candidates for which that small edit produced a large jump
in proof-search effort. The \emph{Hard Neighbours} (HN) score measures
this jump relative to the edit distance from easier reference
statements. As baselines we use random selection, absolute hardness,
hardness per token, and shortest statements.

Across the three domains, our comparisons yield three findings.
First, the generation method has a large effect on the prover's improvement on the set benchmarks. Finetuning on proof traces from HN-selected perturbed statements outperforms finetuning on Minimo-generated statements in all three domains under best-first search, by 7 to 13 percentage points; random selection from the same pool is a competitive baseline, already improving over Minimo by 6 to 9 points (see Table~\ref{tab:overall-solve-summary}). The advantage extends to benchmark levels where
Minimo-trained provers solve no problems. This finding also holds under rollout evaluation in logic and groups, while Minimo achieves a slightly higher peak solve rate in natural-number multiplication.
Second, selection yields additional training gains in logic and groups,
but no criterion consistently improves both peak solve rate and coverage
over random selection across all three domains. Selecting the hardest provable
conjectures is not the strongest criterion in any domain under BFS. In a separate
experiment, we inject benchmark theorems into the candidate pool and
measure whether they are selected by the scorers. HN exceeds the random selection in all three domains, but selecting shortest statements is competitive in logic and arithmetic and selects the most benchmark theorems in groups. Third, evaluation choices affect the conclusions. A checkpoint's solve rate can decline while coverage across checkpoints continues to grow.
Search also affects the returned proof quality: on matched solved subsets,
rollout proofs are around two times as long as BFS proofs on average,
and a concrete example contains repeated steps that leave the proof
obligation unchanged (Table~\ref{tab:contraposition-traces} in
Appendix~\ref{app:proof-lengths}).

Our contributions are: (1) A single-round study in Peano environment that examines conjecture generation,
selection, and evaluation using approximately matched training samples. (Sections~\ref{sec:methods}--\ref{sec:evaluation}). (2) A structural-perturbation generator requiring no learned generation
model, and the finding that its proved candidates provide better training
signal than the Minimo pool under BFS in all three domains
(Section~\ref{sec:results}). (3) The Hard Neighbours (HN) selection score, which combines structural
similarity with relative proof-search difficulty to select prover-training
data. HN gives the largest selection gains in propositional logic where it exceeds Random by around 5 percentage points of peak solve rate and 7.5 percentage points of coverage, though no selection method improves consistently across all three
domains (Section~\ref{sec:results}). (4) Difficulty-graded benchmarks for three formal domains and an
analysis of how search procedure and evaluation measure affect the
conclusions (Sections~\ref{sec:evaluation}--\ref{sec:results}).

\section{Related Work}
\label{sec:related-work}
\begin{figure}[!t]
\centering
\resizebox{0.7\textwidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  stmt/.style={font=\small},
  tnode/.style={font=\small, inner sep=1.5pt},
  note/.style={font=\small, text=black!60, align=center},
  dom/.style={font=\small\bfseries, text=black!75},
  swap/.style={<->, thick, orange!80!black, bend right=50},
]
\begin{scope}[shift={(0,0)}]
  \node[dom] at (1.6,2.35) {Propositional logic};
  \node[stmt] at (1.6,1.7) {$(A\land B)\to(A\land B)$};
  \node[tnode] (r) at (1.6,0.95) {$\to$};
  \node[tnode] (h) at (0.7,0.25) {$A\land B$};
  \node[tnode] (c) at (2.5,0.25) {$\land$};
  \node[tnode, text=blue!70!black]  (l1) at (2.0,-0.5) {$A$};
  \node[tnode, text=green!40!black] (l2) at (3.0,-0.5) {$B$};
  \draw (r)--(h); \draw (r)--(c); \draw (c)--(l1); \draw (c)--(l2);
  \draw[swap] (l1.south) to (l2.south);
  \node[stmt] at (1.6,-1.55) {$(A\land B)\to({\color{green!40!black}B}\land{\color{blue!70!black}A})$};
\end{scope}
\begin{scope}[shift={(5.35,0)}]
  \node[dom] at (1.6,2.35) {Natural-number multiplication};
  \node[stmt] at (1.6,1.7) {$a\times 0=0$};
  \node[tnode] (r) at (1.6,0.95) {$=$};
  \node[tnode] (m) at (0.85,0.25) {$\times$};
  \node[tnode] (z2) at (2.35,0.25) {$0$};
  \node[tnode, text=blue!70!black]  (l1) at (0.35,-0.5) {$a$};
  \node[tnode, text=green!40!black] (l2) at (1.35,-0.5) {$0$};
  \draw (r)--(m); \draw (r)--(z2); \draw (m)--(l1); \draw (m)--(l2);
  \draw[swap] (l1.south) to (l2.south);
  \node[stmt] at (1.6,-1.55) {${\color{green!40!black}0}\times{\color{blue!70!black}a}=0$};
\end{scope}
\begin{scope}[shift={(10.7,0)}]
  \node[dom] at (1.6,2.35) {Abelian groups};
  \node[stmt] at (1.6,1.7) {$a^{-1}\cdot a=e$};
  \node[tnode] (r) at (1.6,0.95) {$=$};
  \node[tnode] (m) at (0.85,0.25) {$\cdot$};
  \node[tnode] (e2) at (2.35,0.25) {$e$};
  \node[tnode, text=blue!70!black]  (l1) at (0.35,-0.5) {$a^{-1}$};
  \node[tnode, text=green!40!black] (l2) at (1.35,-0.5) {$a$};
  \draw (r)--(m); \draw (r)--(e2); \draw (m)--(l1); \draw (m)--(l2);
  \draw[swap] (l1.south) to (l2.south);
  \node[stmt] at (1.6,-1.55) {${\color{green!40!black}a}\cdot{\color{blue!70!black}a^{-1}}=e$};
\end{scope}
\draw[black!20] (4.55,2.5) -- (4.55,-2.5);
\draw[black!20] (9.9,2.5) -- (9.9,-2.5);
\end{tikzpicture}}
\caption{One perturbation across three domains: swapping two arguments in
a statement's abstract syntax tree yields a new candidate statement.
Colors track the swapped subterms. These are simple syntactic edits that need not preserve truth or increase difficulty; Appendix~\ref{app:perturbation-operations} lists all perturbations we did per
domain.}
\vspace{-0.5cm}
\label{fig:perturbation}
\end{figure}

Computer programs that propose mathematical statements date to AM, Graffiti, and HR~\citep{lenat11984automated,graffiti,colton2001automated}, followed by theory exploration~\citep{johansson2011conjecture} and recently, by LLM based systems that evolve mathematical constructions using search~\citep{novikov2025alphaevolve}, mine literature for finding problems to solve~\citep{zheng2026problemproblemscalablemathematical}. Closest to our work are systems that generate statements to train provers: learned theorem generators~\citep{wang2020learning}, synthetic data at scale~\citep{trinh2024solving} and self play systems that couple the conjecturer and the prover such as Minimo~\citep{poesia2024minimo}, STP~\citep{dong2025stpselfplayllmtheorem} or as as self-generated curriculum~\citep{bailey2026scalingselfplayselfguidance}. These systems typically reward conjectures for being hard but provable, and this difficulty based reward is hackable: conjectures drift towards longer and artificially complex statements. Moreover, generation, selection and evaluation are entangled where gains are hard to attribute to any single component. We study each stage of generation, selection and evaluation in the small scale setup, Peano~\citep{poesia2023peano} and ask whether a learned conjecturer beats a simple perturbation based generation baseline at matched training budget. Similarly, to avoid selecting complex statements, we use a selection score that selects candidates that are structurally close to the starting known statements but relatively harder to prove and compare with selection based on absolute hardness, and examine how the conclusions depend on the evaluation procedures as well.

\begin{figure}[!t]
\centering
\setlength{\abovecaptionskip}{2pt}
\includegraphics[width=\linewidth]{figures/generation_bfs_curves.pdf}
\par\nointerlineskip
\caption{Training on samples from perturbation-based conjecturer yields higher BFS solve rates than training on Minimo-generated conjectures at every
evaluated checkpoint in all three domains. Minimo's solve rate
declines after epoch~30 in logic and epoch~60 in groups, while its
coverage continues to rise: later checkpoints solve new problems
while losing some previously solved ones. Blue curves show the
perturbation-based conjecturer with HN selection. Dashed curves
show solve rate; solid curves with circles show coverage.
Shading denotes $\pm1$ sample SD across three seeds; solid gray
lines show the starting prover's performance.}
\label{fig:generation-comparison}
\end{figure}

\section{Background: The Peano Environment}
\label{sec:background}

We work in Peano~\citep{poesia2023peano}, a formal theorem proving environment. We consider three domains: propositional logic,
natural-number multiplication, and abelian groups. Each domain is specified by a set of axioms and inference rules, listed in Appendix~\ref{app:domain-axioms}. These
domains expose different reasoning requirements, including logical rule
composition and case analysis, equality rewriting, and induction. A proof
state contains a goal and its local context. Peano enumerates the legal
actions available in that state and computes the states resulting from
their execution. In order to arrive at the proof, a learned policy has to select the right actions given the state until all proof states are closed.

\paragraph{Example.}
Consider proving that conjunction is commutative. The statement is written Peano as
\begin{center}
\small\texttt{[('A : prop) -> ('B : prop) -> (and 'A 'B) -> (and 'B 'A)]}
\end{center}
A proof is a sequence of actions. After three introduction actions bind
$A$, $B$, and the assumption $h:A\land B$, Peano enumerates the legal next
steps: five in this state, such as extracting either conjunct of $h$ or
splitting the goal, and the policy chooses among them. Extracting $A$
and $B$ from $h$ and then applying conjunction introduction closes the
goal, for a total of nine actions. Each proof state paired with its chosen
action is one policy training example, and the number of partial proofs a
search expands before finding a proof is our measure of the statement's
cost for the prover (Section~\ref{sec:methods-search}).
Appendix~\ref{app:conjunction-proof} gives the full proof and its nine recorded actions.

\paragraph{Prover}
The prover is a randomly initialised 25M-parameter transformer following~\citet{poesia2024minimo}. Peano enumerates the legal actions at each proof state, and the model scores each state-action pair. During training, actions taken in recorded proofs receive label Y,
while the other legal actions receive label N. At search time, we use the model's predicted probability of Y, normalized over its Y and N predictions, as the action's score, and normalize these scores across the legal actions to obtain the distribution used by proof search
(Appendix~\ref{app:policy-scoring}).

\paragraph{Best-first search.}
\label{sec:methods-search}
Policy-guided best-first search (BFS) prioritizes partial proofs by their cumulative log-probability, following
GPT-f~\citep{polu2020generativelanguagemodelingautomated}. It maintains a priority queue of partial proofs; at each iteration it removes the highest-priority partial proof, explores its legal next actions, and adds the resulting unfinished proofs to the queue. We measure \emph{search effort} by the number of partial proofs removed from the
queue for expansion, or \emph{queue removals}; the search budget limits this count. Search effort differs from \emph{proof length}, which counts the actions in the returned proof. We use BFS without a learned value
function so that differences in proving performance can be attributed to the training data rather than to the value model or search hyperparameters, as in MCTS-style
provers~\citep{lample2022hypertreeproofsearchneural,poesia2024minimo}. Algorithm~\ref{alg:bestfirst} in Appendix~\ref{app:bestfirst-search} gives the full procedure.

\paragraph{Policy rollouts.}
\label{sec:methods-rollouts}
As a second search procedure, policy rollout search
(Algorithm~\ref{alg:rollout} in Appendix~\ref{app:rollout-search})
follows a single proof trajectory per attempt, choosing one legal action
at a time for the leftmost open subgoal. Unlike BFS, it maintains no
frontier of alternative paths and does not backtrack within an attempt.
A greedy attempt always chooses the highest-scoring action; if it fails,
subsequent attempts restart from the original statement and sample actions from the policy distribution.

\paragraph{Minimo as a learned conjecturer.} Our learned-generation baseline is the Minimo
conjecturer~\citep{poesia2024minimo}, which learns to conjecture and prove
through an iterative self-play loop in Peano, starting from randomly
initialized parameters: the conjecturer generates well-formed statements
through constrained decoding and type-directed synthesis, and learns to
target hard but provable conjectures from proof-search feedback.

\begin{figure}[!t]
\centering
\setlength{\abovecaptionskip}{2pt}
\includegraphics[width=0.8\linewidth,trim=0 6bp 0 0,clip]{figures/bfs_paired_bars.pdf}
\par\nointerlineskip
\caption{Selection gains vary by domain under best-first search at a
4,000-removal budget. Selection helps most in logic, where HN improves
on Random by about 5 percentage points in peak solve rate and 8 points
in coverage. In groups, Hard/length leads, exceeding Random's peak
solve rate by about 3 points;
in natural-number multiplication, no method exceeds Random's peak.
Each pair shows peak solve rate (dark, left) and coverage (light, right)
(Section~\ref{sec:evaluation-metrics})}
\vspace{-10pt}
\label{fig:selection-comparison}
\end{figure}

\section{Conjecture Generation}
\label{sec:methods-generation}
\label{sec:evaluation-pools}
\label{sec:methods}
\label{sec:methods-perturbation}

\paragraph{Generation by Structural Perturbation.} We generate candidates by editing the abstract syntax trees (ASTs) of seed statements, without training a conjecture generator. Appendix~\ref{app:generation-seeds} lists the initial seeds for each domain. Each edit changes a selected subexpression or its variables.
Figure~\ref{fig:perturbation} illustrates the idea across the three domains.
In propositional logic, for example, exchanging the conjuncts in the conclusion
of $(A\land B)\to(A\land B)$ produces $(A\land B)\to(B\land A)$.
The operations include replacing or exchanging variables, introducing a fresh variable, changing an operator,
adding or removing a unary operation, and inserting, removing, or replacing subexpressions. We instantiate these operations with the vocabulary of each domain: logical connectives and negation in propositional logic; addition, multiplication, and successor in arithmetic; and multiplication and inverse
in groups. For the equational domains, edits can also add or remove equality hypotheses. These are candidate-generating operations, not inference rules: they need not preserve truth. For example, replacing conjunction by disjunction in $(A\land B)\to A$ produces $(A\lor B)\to A$, which is false. Appendix~\ref{app:perturbation-operations} specifies the operations for each domain. For each domain, we start with easiest set of problems (axioms) and then apply these edits to form more statements. The new statements become seeds and then this process is repeated for five times. 

\paragraph{Generation by a learned conjecturer.} Our learned-generation baseline uses the Minimo conjecturer introduced in Section~\ref{sec:background}. We collect candidates from Minimo across its five training iterations. 

\paragraph{Filtering} Candidates from either source are deduplicated, checked for well-formedness in Peano, and we simply discard candidates refuted by an oracle
(Z3~\citep{demoura2008z3} for logic and multiplication, finite-model counterexample search for
groups). The surviving candidates are then submitted to proof search,
and only those statements that can be proved by base model are passed to next stage of conjecture selection.
(Section~\ref{sec:methods-selection}).
Appendix~\ref{app:generation-details} gives the pool construction
details and sizes.

\section{Conjecture Selection}
\label{sec:methods-selection}

Given a large list of candidate conjectures which can be proved by a base model, it is unclear if all candidates are equally interesting and informative to selected as ``conjectures" and can aid further in development of stronger provers. Recent work often favors statements that are hard but still
provable for the current prover
\citep{poesia2024minimo,dong2025stpselfplayllmtheorem}. 
However, selecting conjectures by hardness alone is weak as it can favor long, mechanical statements, which may have little learning utility. To address this, we develop a novel notion of hardness, called as \emph{Hard Neighbors} which brings out the concept of hardness relative to some reference statements. The idea of Hard Neighbours (HN), is to reward those difficult statements which are structurally and syntactically similar to easier reference statements(Figure~\ref{fig:hn-intuition}) but are themselves very hard, i.e they require disproportionate search effort compared to reference statements. We further compare this selection strategy with the notions popular in literature like selecting shorter statements only, selecting hard statements only as well as selecting statements randomly out of generated pool. 
\begin{wrapfigure}{r}{0.52\textwidth}
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[>=Stealth, font=\scriptsize,
  stmt/.style={draw=black!60, rounded corners=2pt,
    inner sep=2.5pt, align=center},
  note/.style={font=\tiny, text=black!60},
  ray/.style={->, black!55, thick},
  dlab/.style={fill=white, inner sep=1pt,
    font=\tiny, text=black!60},
]
  \node[stmt, fill=blue!6] (r) at (0,0)
    {$((A\to A)\to A)\to A$\\[-1pt]
    {\tiny reference $r$ (easy)}};

  \node[stmt, fill=red!55, text=white, draw=black,
    line width=1.1pt, above=6mm of r] (nh)
    {$((A\to \mathbf{B})\to A)\to A$\\[-1pt]
    {\tiny Peirce's law}\\[-1pt]
    {\tiny\bfseries selected: small edit, high search cost}};

  \node[stmt, fill=blue!6, below=6mm of r] (ne)
    {$((A\to A)\to \mathbf{B})\to B$\\[-1pt]
    {\tiny still trivial}\\[-1pt]
    {\tiny not selected: small edit, low search cost}};

  \node[stmt, fill=red!55, text=white,
    right=9mm of r] (fh)
    {$(A\land A)\to(A\lor A)\to$\\[-1pt]
    $\neg\neg(B\land B)\to B$\\[-1pt]
    {\tiny long, mechanical}\\[-1pt]
    {\tiny not selected: many edits away, high search cost}};

  \draw[ray] (r) -- (nh)
    node[dlab, midway] {$d=1$};
  \draw[ray] (r) -- (ne)
    node[dlab, midway] {$d=1$};
  \draw[ray] (r) -- (fh)
    node[dlab, midway] {$d\gg1$};
\end{tikzpicture}%
}

\caption{Hard Neighbours: small structural changes can
produce large jumps in proof-search difficulty. Red marks costly
statements; the thick border marks the HN selection.}
\vspace{-10pt}
\label{fig:hn-intuition}
\end{wrapfigure}

\paragraph{Hard Neighbours (HN).}
Given a large set of statements from the perturbation pipeline, (from section \ref{sec:methods-perturbation}, the goal of selection strategy is to determine the most useful conjectures for prover's improvement, out of this vast pool.
For each 
candidate $c$, we perform the best first search and collect its proof (we have the proof for all candidates because we filter the candidates which can be proven by the base prover in the previous step). As a proxy for search effort, we define hardness (denoted as $b(c)$) as the number of queue
removals used to prove the conjecture $c$. We further define log-hardness as $h(c)=\log(1+b(c))$. 

We also define a distance metric which captures syntactic difference between any two statments. Let $d(a,b)$ be the Levenshtein distance between the token
sequences of statements $a$ and $b$, using unit-cost insertions,
deletions, and substitutions. 
Lastly, a reference set is used to compute the utility or value of each candidate $c$. We initialize this reference set with domain's available proved axiom level statements at round t=0 and each subsequent round builds a new reference set as described below.  At selection round $t$, let $R_t$ be the reference set
and $R_t^{<}(c)=\{r\in R_t:b(r)<b(c)\}$ be the references which are strictly easier than $c$ as determined by the hardness metric $b(c)$. For candidate c with a non-empty reference set,
we define
\begin{equation}
\operatorname{HN}(c;R_t)=
\frac{1}{|R_t^{<}(c)|}
\sum_{r\in R_t^{<}(c)}
\frac{h(c)-h(r)}{\max\{d(c,r),1\}}.
\label{eq:hn-score}
\end{equation}

The score averages the log-hardness gap per unit token edit
distance over all easier references, rewarding candidates which are substantially harder than the reference statement $r$ but are closer in token Levenshtein distance space. Candidates with no easier reference are skipped for that round. In each round, we promote the $m$ highest-scoring eligible candidates, and use them as the reference set for the next round. The union of promoted candidates over all rounds forms the HN candidate set. Promotion stops when no candidate qualifies, the pool is exhausted, or the round limit is reached. The prover, candidate pool, and measured search costs remain
fixed throughout this procedure. The starting axiom seeds are not included in the final pool and at every round, already promoted candidates are excluded from further selection.   Appendix~\ref{app:selection-details}
gives the pseudocode, domain-specific settings, and
implementation details.

\paragraph{Other selection measures.}
We compare HN with four alternatives applied to the same proved
pool. \emph{Random} selects candidates uniformly without
replacement. \emph{Hardest} ranks them by decreasing $b(c)$.
\emph{Hard/length} ranks them by decreasing
$b(c)/\max\{\ell(c),1\}$, where $\ell(c)$ is the statement's
token count. \emph{Shortest} ranks them by increasing $\ell(c)$.
Statement length and HN distance use the same tokenization,
described in Appendix~\ref{app:selection-details}.

\section{Conjecture Evaluation}
\label{sec:evaluation}

We evaluate conjectures in two ways: their utility as training data for a
prover, and recovery of known mathematical statements from a larger candidate
pool. The first is our primary evaluation, while the second tests selection
without finetuning a prover. The two evaluations are complementary. Prover improvement measures whether selected proofs help a specific prover on a specific benchmark;
benchmark recovery measures whether a selector favors statements 
considered worth stating in the benchmark, independently of any training. Neither alone
captures mathematical interest, so we report both.

\subsection{Prover Improvement}
\label{sec:evaluation-improvement}

\paragraph{Experimental design.}
\label{sec:evaluation-design}

Within each domain, all finetuning comparisons start from the same prover
checkpoint and use the same domain axioms. We study a single round of data
selection and prover finetuning, rather than repeatedly updating the
conjecturer and prover in a bootstrapping loop. To compare candidate sources, we do supervised finetuning (SFT) on learned Minimo conjectures or a random selection from the structural-perturbation pool. To compare selection methods, we apply the procedures in Section~\ref{sec:methods-selection} to
the same proved perturbation pool. 

\paragraph{Proof data and finetuning budgets.}
\label{sec:evaluation-training}
Each successful proof provides state-action training examples.
At each visited state, the action taken in the proof is
labeled Y, while the other legal actions are labeled N.
Appendix~\ref{app:training-examples} describes the example format
and how we assemble the training datasets. Only the policy is trained;
no separate value-function is trained. Within each domain, we match the target number of distinct labeled state-action examples across methods, instead of the number of selected conjectures. Longer proofs and states with more legal actions can
contribute more examples, so equal numbers of conjectures would not
necessarily provide equal amounts of training data. We set the
budgets from the available Minimo training data: 1,800 examples for
propositional logic, 3,020 for arithmetic, and 13,204 for abelian
groups. We select complete proofs, stopping before the next proof
would exceed the budget. We use three seeds for data selection. Appendix~\ref{app:finetuning} gives the finetuning settings, Appendix~\ref{app:training-examples} describes the example format and dataset construction, and Appendix~\ref{app:training-dataset-sizes} reports the actual conjecture and example counts for each method and seed.

\paragraph{Benchmarks and evaluation search.}
\label{sec:evaluation-search}

For evaluation, we designed benchmarks consisting of level wise problems going from easier to harder problems. We construct these benchmarks using frontier models: GPT-5.6~\citep{openai2026gpt56systemcard} and Claude Opus 4.8~\citep{anthropic2026claudeopus48} iteratively, and verify the correctness of the statements using solvers such as Z3 (more details in Appendix~\ref{app:oracle-filtering}).
We evaluate on 80 propositional-logic problems across six levels,
120 arithmetic problems across five levels, and 59 abelian-group
problems across five levels. Appendix~\ref{app:benchmark-levels}
describes the levels and gives their problem counts in
Table~\ref{tab:evaluation-benchmarks}. The levels organize
statements by their reasoning requirements. We report both overall and level-wise performance. We evaluate with both search procedures from Section~\ref{sec:background}. For best-first search, each problem has a budget of 4,000 queue removals and a 600-second time limit. For rollouts, each problem receives a greedy attempt followed by up to 16
sampled attempts at temperature 1, each limited to 60 recorded actions, under a 600-second time budget. A problem counts as solved if any attempt succeeds.

\paragraph{Performance measures.}
\label{sec:evaluation-metrics}

Our basic metric is the fraction of benchmark problems solved at a given
finetuning checkpoint, averaged over the three seeds. We examine these
checkpoint-wise curves as we train the model alongside two measures. \emph{Peak solve
rate} is the maximum over evaluated checkpoints, of the three-seed mean
solve rate. \emph{Coverage} is the fraction solved by at least one evaluated
checkpoint within a seed, subsequently averaged over seeds. Coverage measures
the breadth of solutions obtained over training.

\subsection{Benchmark-Theorem Recovery}
\label{sec:evaluation-recovery}
The training experiment measures whether selected proofs help a
particular prover improve. Its outcome depends on what the prover
already knows and how effectively it learns from those proofs;
it does not directly measure the mathematical value of the selected
statements. We therefore consider a second question:
does a selection method prioritize known benchmark theorems when
they appear among other proved conjectures? To answer the same, we construct an augmented pool containing
proved perturbation candidates, benchmark theorems, and learned Minimo
conjectures. All statements must be proved by the starting prover before
they can be selected. We then apply the selection procedures from
Section~\ref{sec:methods-selection}. Table~\ref{tab:recovery-pools} in
Appendix~\ref{app:recovery-pools} gives the original proved source-pool sizes.
For each method, we report the number and fraction of available benchmark
theorems that it selects. We also report the number of selected Minimo
conjectures. Thus, the experiment asks whether a selection method favors
known benchmark theorems within the subset of statements already accessible
to the starting prover.

\section{Results and Analysis}
\label{sec:results}

Figure~\ref{fig:generation-comparison} compares prover learning curves
for HN-selected perturbations and Minimo-generated conjectures.
Table~\ref{tab:overall-solve-summary} in
Appendix~\ref{app:overall-solve-summary} reports peak solve rates and
coverage for all methods under both search procedures.

\begin{wrapfigure}[16]{r}{0.58\textwidth}
\vspace{-1.5\intextsep}
\setlength{\abovecaptionskip}{3pt}
\setlength{\belowcaptionskip}{0pt}
\setlength{\parskip}{0pt}
\centering
\includegraphics[width=\linewidth]{figures/bfs_search_effort_main.pdf}\par
\caption{BFS solve rate versus search effort in propositional logic
at epochs 30 (left) and 100 (right). Minimo and HN show three-seed
means with $\pm1$ sample SD shading; Base (solid gray) is the
starting prover baseline.}
\label{fig:search-effort-main}
\end{wrapfigure}

\paragraph{Structural perturbations outperform learned conjecturing.}
Across all three domains, finetuning on HN-selected proved
perturbations yields higher BFS solve rates than finetuning on
Minimo-generated conjectures at matched training-example budgets
(Figure~\ref{fig:generation-comparison}).
Peak solve rate improves by 13, 9, and 7 percentage points
in propositional logic, multiplication, and abelian groups,
respectively. The corresponding coverage gains are 16, 6,
and 6 points (Table~\ref{tab:overall-solve-summary}).
The learning curves also show why checkpoint solve rate and
coverage should be distinguished. For HN in multiplication,
solve rate falls from about 55\% at epoch 20 to 50\% at
epoch 100, while coverage increases from about 56\% to 58\%.
Later checkpoints therefore solve some previously unsolved
problems even as their overall solve rate declines.
Minimo exhibits the same pattern in logic and groups
(Figure~\ref{fig:generation-comparison}). Under rollout evaluation, which combines a greedy attempt with
up to 16 sampled attempts, HN-selected perturbations also
outperform Minimo in both peak solve rate and coverage in logic
and groups. Multiplication is the exception: Minimo leads HN
by about 2 percentage points in peak solve rate (Figure~\ref{fig:rollout-comparison};
Table~\ref{tab:overall-solve-summary}). Minimo rollout improvements in multiplication mainly come from sampled attempts.  Minimo’s greedy-only peak is lower than HN's.
(Figure~\ref{fig:greedy-learning} in
Appendix~\ref{app:additional-diagnostics}).

\paragraph{HN matches Minimo's solve rate with far less search.}

In propositional logic at epoch~100, HN reaches about 38\% solve
rate within 100 queue removals, whereas Minimo requires full 4000
removals to reach the same rate. At the full 4,000-removal budget,
HN solves about 54\% of problems, compared with Minimo's 38\%
(Figure~\ref{fig:search-effort-main}). We see similar findings when effort is measured in policy action evaluations rather than queue removals.
(Appendix~\ref{app:search-effort}).

\paragraph{Selection is domain dependent.}
To separate the benefit of perturbation generation from that of
selection, we first compare Random with Minimo. Under best-first
search, Random improves peak solve rate over Minimo by about
8, 9, and 6 percentage points in propositional logic,
multiplication, and abelian groups, respectively. The corresponding
coverage gains are about 8, 6, and 4.5 points
(Table~\ref{tab:overall-solve-summary}). Comparing selectors on the same proved perturbation pool, best-first search reveals the largest selection gains in
propositional logic (Figure~\ref{fig:selection-comparison}).
HN achieves the highest peak solve rate and coverage, exceeding
Random by about 5 and 7.5 percentage points, respectively.
Hardest also improves both metrics, but by smaller margins of
about 3 and 5 points. In multiplication, no selector exceeds
Random's peak solve rate, and the largest coverage gain,
achieved by HN, is only about 0.3 points. In abelian groups,
Hard/length achieves the highest peak solve rate and coverage,
outperforming Random by about 3 and 2 points, respectively.
Selection therefore improves performance in logic and groups,
but the strongest selector differs between them. Selecting
solely by absolute hardness is not the strongest approach
in either domain.

\Needspace{23\baselineskip}
\begin{wrapfigure}[17]{r}{0.5\textwidth}
\vspace{-\intextsep}
\setlength{\abovecaptionskip}{3pt}
\setlength{\belowcaptionskip}{0pt}
\setlength{\parskip}{0pt}
\centering
\includegraphics[width=\linewidth,trim=0 5bp 0 5bp,clip]{figures/proof_lengths_main.pdf}\par
\caption{Rollout proofs are about $1.5\times$ as long as BFS proofs in logic and $2$--$3\times$ as long in arithmetic and groups. Bars show mean lengths on matched solved problems
(Appendix~\ref{app:proof-lengths}).}
\label{fig:proof-lengths-main}
\end{wrapfigure}

\paragraph{HN leads benchmark recovery in logic and arithmetic.}
HN recovers 46\% of the available benchmark theorems in
propositional logic and about 30\% in arithmetic
(Table~\ref{tab:recovery-results}), compared with about 38\% and 26\% for Shortest. Selection by absolute hardness does not recover any benchmark theorems in logic and only 7.4\% in arithmetic. In abelian groups, however, Shortest recovers about 67\%,
twice the 33\% recovered by HN, Hardest, and Hard/length. HN and Shortest differ substantially in how frequently they select Minimo conjectures. For example, in logic, Shortest selects around 46\%
of the available Minimo conjectures, compared with only 1\% for HN. Recovery is a sanity check, not a target: the pool contains thousands of uncurated proved conjectures, some of which may be more useful or more interesting than the benchmark theorems, so a selector that ranks
a benchmark theorem below one of them is not necessarily wrong. We therefore read recovery rates as evidence of what each selector prefers rather than as a score to maximize.

\paragraph{Rollouts produce longer proofs on average.}
We compare BFS and rollout proof lengths on common solved problems at each seed and checkpoint (Figure~\ref{fig:proof-lengths-main}).
Mean rollout proof lengths are
1.3--1.6 times the BFS lengths in propositional logic,
2--2.6 times in arithmetic, and 2--3.4 times in abelian
groups (Figure~\ref{fig:appendix-proof-lengths}). This additional length is mostly redundant. For example, a
29-action rollout proof of contraposition contains nine repeated ex-falso applications, each taking two recorded actions without changing the proof obligation. Removing these repetitions yields exactly the corresponding 11-action BFS proof
(Table~\ref{tab:contraposition-traces} in Appendix~\ref{app:proof-lengths}).

\section{Conclusions and Limitations}
\label{sec:conclusion}
Separating generation, selection, and evaluation, we found that in our Peano experiments the generator matters most: finetuning on structurally perturbed conjectures outperforms finetuning on the learned Minimo conjecturer under best-first search in all three domains, by 6 to 13 points in peak solve rate, even with random selection from the perturbation pool. In propositional logic, the perturbation-trained prover also matches Minimo's solve rate with about 40 times less search. Selection adds smaller gains: Hard Neighbours helps most in propositional logic, but no selection method leads in every domain, and selecting the hardest conjectures is never the best choice on its own. Evaluation choices affect these conclusions: Minimo performs better in natural-number multiplication under rollout evaluation, a checkpoint's solve rate can decline while coverage grows, and rollouts return longer proofs on matched solved problems. Together these findings make structural perturbation with random selection the baseline that new conjecturers should be measured against.
Our study is limited to three elementary domains, a small policy,
and one round of selection and finetuning from a fixed starting
checkpoint. It is therefore not clear whether the findings would extend to larger pretrained provers or subsequent conjecture--prove--train iterations.
We measure usefulness through improvement on a finite benchmarks. HN similarly
measures difficulty relative to a particular prover and reference
set. Moreover, selection considers only candidates proved within
the search budget. Assessing mathematical interest of unproved conjectures remains a broader challenge. Future work should develop better selection measures beyond proof difficulty, assess conjectures for which no proof
has yet been found, and investigate whether selected conjectures
can improve a learned generator over successive rounds. Extending
these comparisons to larger provers involving LLMs and richer mathematics in Lean would be crucial next steps.

\subsection*{Acknowledgments}
Ayush Agrawal, Navin Goyal, and Aaron Courville acknowledge Renaissance
Philanthropy's AI for Math Fund for supporting conjecturing research in
our group. Ayush Agrawal also acknowledges support from the Fonds de
recherche du Québec: this work was supported by a grant (2010362,
\url{https://doi.org/10.69777/2010362}) from the Fonds de recherche du
Québec. Ayush Agrawal and Navin Goyal thank Siddhartha Gadgil and Timothy Gowers for
helpful discussions and feedback.

\subsection*{Author contributions}
Ayush Agrawal led the project, framed the three design questions of generation,
selection, and evaluation, conceived the main ideas of structural
perturbations and Hard Neighbours, designed and ran all the
experiments, and wrote and edited the paper. Vedant Shah took part
in project discussions, performed sanity checks on the
propositional-logic benchmark, and helped with paper formatting. Navin
Goyal, Ankit Anand, and Aaron Courville served in advisory roles. Navin
Goyal suggested the line of research, helped design the research
questions for the Minimo and Peano setups and the difficulty-graded
benchmarks, and gave feedback on the writing. Ankit Anand contributed to
the design of the Hard Neighbours score and its ablations, directed the
overall scope of the work, and helped write the paper. Aaron Courville
gave feedback on experiment design decisions and helped write the
paper's motivation.

\bibliography{iclr2027_conference}
\bibliographystyle{iclr2027_conference}

\clearpage
\appendix
\section{Perturbation Operations}
\label{app:perturbation-operations}

Each perturbation edits a statement's AST, rather than its proof. Applicable
edits are enumerated at eligible nodes, sampled subject to the per-operator
cap, and checked for statement well-formedness in Peano. None of these
operations is assumed to preserve truth. In the descriptions below, a
\emph{local} edit affects the selected subtree, whereas a \emph{global} edit
affects the full statement body.

\subsection{Variable Operations}

The following four operations are shared across the domains, using variables
of the appropriate domain type.
\begin{itemize}
\item \textbf{Replace a variable} (\texttt{replace\_var}). Replace one occurrence of a declared
variable by another declared variable.
\item \textbf{Exchange variables} (\texttt{swap\_vars}). Exchange two declared
variables that both occur in the selected subtree, leaving the rest of the
statement unchanged.
\item \textbf{Identify variables} (\texttt{rename\_all}). Globally replace one declared variable by
another and remove the redundant declaration. This identifies two variables;
it is not merely an alpha-renaming.
\item \textbf{Introduce a variable} (\texttt{add\_var}). Replace a selected proposition in logic,
or a selected domain term in arithmetic or groups, by a fresh variable and
add its declaration.
\end{itemize}

\subsection{Propositional Logic}

The four variable operations and the eight operations below form the
12-operator propositional generator. Here $P,Q$ are proposition-valued
subexpressions, $A,B$ are declared proposition variables, and
$\circ\in\{\land,\lor,\leftrightarrow,\to\}$.
\begin{enumerate}
\item \textbf{Change connective} (\texttt{change\_op}): replace the connective
of $P\circ Q$ by a different member of the connective set, retaining both
operands.
\item \textbf{Reverse implication} (\texttt{flip\_arrow}): replace
$P\to Q$ by $Q\to P$ when the two sides differ syntactically.
\item \textbf{Add negation} (\texttt{negate}): replace $P$ by $\neg P$.
\item \textbf{Remove negation} (\texttt{unnegate}): replace $\neg P$ by $P$.
\item \textbf{Wrap} (\texttt{wrap}): replace $P$ by $P\circ A$ or $A\circ P$.
\item \textbf{Unwrap} (\texttt{unwrap}): remove an immediate child that is a
declared variable from a binary connective or implication, retaining its
sibling in place of the parent.
\item \textbf{Delete a subtree} (\texttt{delete}): remove either child of a
binary connective or implication and replace the parent by the other child.
Unlike \texttt{unwrap}, the removed child need not be a variable.
\item \textbf{Replace by a binary expression} (\texttt{replace\_with}):
replace $P$ by $A\circ B$, with
$\circ\in\{\land,\lor,\leftrightarrow\}$. Here $A$ and $B$ may coincide;
this operation does not introduce an implication.
\end{enumerate}

\subsection{Natural-Number Arithmetic}

The arithmetic generator also has 12 operators: the four variable operations
and the eight below. Terms $t,u$ have type $\mathsf{nat}$; $a,b$ are declared
natural-number variables; $P,Q$ are formulas; and $s$ denotes successor.
Equality is a formula constructor, not a replaceable arithmetic operator.
\begin{enumerate}
\item \textbf{Change arithmetic operator} (\texttt{change\_op}): exchange
$+$ and $\times$ at a binary term node, retaining its operands.
\item \textbf{Reverse implication} (\texttt{flip\_arrow}): replace
$P\to Q$ by $Q\to P$ when the sides differ syntactically.
\item \textbf{Add successor} (\texttt{negate}): replace $t$ by $s(t)$.
The implementation name is inherited from the propositional generator;
this operation is not logical negation.
\item \textbf{Remove successor} (\texttt{unnegate}): replace $s(t)$ by $t$.
\item \textbf{Add an equality hypothesis} (\texttt{wrap}): replace $P$ by
$(a=b)\to P$, using two distinct declared variables.
\item \textbf{Remove a hypothesis} (\texttt{unwrap}): replace $P\to Q$ by $Q$.
\item \textbf{Delete a subtree} (\texttt{delete}): remove either operand of
$t+u$ or $t\times u$, retaining its sibling, or remove either side of an
implication and retain the other. Equality and successor nodes are not
eligible parents for this operation.
\item \textbf{Replace by an arithmetic expression} (\texttt{replace\_with}):
replace a term by $a+b$ or $a\times b$, allowing $a=b$ as variable choices.
\end{enumerate}

\subsection{Abelian Groups}

The group generator has 13 operators: the four variable operations and the
nine below. Terms $t,u$ and declared variables $a,b$ have the group type;
$P,Q$ are formulas. There is no connective-change analogue for group terms,
since the vocabulary has a single binary group operation.
\begin{enumerate}
\item \textbf{Reverse implication} (\texttt{flip\_arrow}): replace
$P\to Q$ by $Q\to P$ when the sides differ syntactically.
\item \textbf{Add inverse} (\texttt{inv\_wrap}): replace $t$ by $t^{-1}$.
\item \textbf{Remove inverse} (\texttt{inv\_unwrap}): replace $t^{-1}$ by $t$.
\item \textbf{Add an equality hypothesis} (\texttt{wrap}): replace $P$ by
$(a=b)\to P$, using two distinct declared variables.
\item \textbf{Remove a hypothesis} (\texttt{unwrap}): replace $P\to Q$ by $Q$.
\item \textbf{Delete a subtree} (\texttt{delete}): remove either factor of
$t\cdot u$ and retain the other, or remove either side of an implication and
retain the other. Equality and inverse nodes are not eligible parents.
\item \textbf{Replace by a product} (\texttt{replace\_with}): replace a term
by $a\cdot b$, allowing the two variables to coincide.
\item \textbf{Extend a product} (\texttt{op\_wrap}): replace $t$ by
$t\cdot a$ or $a\cdot t$. Unlike replacement by a product, this retains $t$.
\item \textbf{Insert an inverse pair} (\texttt{inv\_pair}): replace $t$ by
$t\cdot t^{-1}$ or $t^{-1}\cdot t$.
\end{enumerate}

When an edit removes a variable's last occurrence through subtree removal,
the generator removes the orphaned declaration where applicable. Variable
identification also removes the redundant declaration, and the remaining
declarations are renamed contiguously. Generated strings are deduplicated;
no-op outcomes and statements identical to the current inputs are excluded.

\section{Conjecture Generation Details}
\label{app:generation-details}

\paragraph{Seed statements.}
\label{app:generation-seeds}
Tables~\ref{tab:generation-seeds-logic}--\ref{tab:generation-seeds-groups}
list the seed statements for the three domains in mathematical notation, that are used for the starting perturbations round. The full domain theories and built-in equality
rules are listed in Appendix~\ref{app:domain-axioms}.

\begin{table}[H]
\caption{Propositional-logic generation seeds. $A$, $B$, and $C$ are
propositions, and $\bot$ denotes false. All fourteen statements,
including disjunction elimination (\texttt{or\_e}), are used for generation.
Identity is handled by Peano's $intro$ tactic.}
\label{tab:generation-seeds-logic}
\medskip
\centering
\begin{tabular}{ll}
\hline
Rule & Seed statement \\
\hline
Identity & $A\to A$ \\
\texttt{and\_el} & $(A\land B)\to A$ \\
\texttt{and\_er} & $(A\land B)\to B$ \\
\texttt{and\_i} & $A\to B\to(A\land B)$ \\
\texttt{or\_il} & $A\to(A\lor B)$ \\
\texttt{or\_ir} & $B\to(A\lor B)$ \\
\texttt{iff\_el} & $(A\leftrightarrow B)\to(A\to B)$ \\
\texttt{iff\_er} & $(A\leftrightarrow B)\to(B\to A)$ \\
\texttt{not\_e} & $\neg A\to A\to\bot$ \\
\texttt{exfalso} & $\bot\to A$ \\
\texttt{iff\_i} & $(A\to B)\to(B\to A)\to(A\leftrightarrow B)$ \\
\texttt{em} & $A\lor\neg A$ \\
\texttt{not\_i} & $(A\to\bot)\to\neg A$ \\
\texttt{or\_e} & $(A\lor B)\to(A\to C)\to(B\to C)\to C$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[H]
\caption{Arithmetic generation seeds. $a,n,m\in\mathbb{N}$ and
$s$ denotes successor.}
\label{tab:generation-seeds-arithmetic}
\medskip
\centering
\begin{tabular}{ll}
\hline
Identifier & Seed statement \\
\hline
\texttt{refl} & $a=a$ \\
\texttt{plus\_z} & $n+0=n$ \\
\texttt{plus\_s} & $n+s(m)=s(n+m)$ \\
\texttt{times\_z} & $n\times 0=0$ \\
\texttt{times\_s} & $n\times s(m)=n+(n\times m)$ \\
\hline
\end{tabular}
\end{table}

\begin{table}[H]
\caption{Abelian groups generation seeds.
$a,b,c\in G$, $e$ is the
identity, and $a^{-1}$ is the inverse of $a$.}
\label{tab:generation-seeds-groups}
\medskip
\centering
\begin{tabular}{ll}
\hline
Rule & Seed statement \\
\hline
\texttt{eq\_refl} & $a=a$ \\
\texttt{id\_l} & $e\cdot a=a$ \\
\texttt{inv\_l} & $a^{-1}\cdot a=e$ \\
\texttt{op\_comm} & $a\cdot b=b\cdot a$ \\
\texttt{op\_assoc} & $(a\cdot b)\cdot c=a\cdot(b\cdot c)$ \\
\hline
\end{tabular}
\end{table}

\paragraph{Oracle filtering.}
\label{app:oracle-filtering}
Structural perturbations can produce false statements, so we filter
candidates before spending compute on Peano proof search. This is done for efficiency reasons do that we don't waste compute on false statements. For
propositional logic and arithmetic, we use Z3~\citep{demoura2008z3}
to check whether the negation of a candidate is satisfiable.
Propositional statements are encoded as Boolean formulas; arithmetic
statements use non-negative integers with the usual addition,
multiplication, and successor operations. An unsatisfiable negation
establishes validity under this encoding. We implement domain-specific parsers for the supported Peano
statement syntax. The parsed expressions are translated into
Z3 formulas for propositional logic and arithmetic, or evaluated
directly in finite abelian groups for the group domain. We retain only candidates
with this verdict in the propositional and arithmetic perturbation
pools, excluding counterexamples, unknown results, and translation
failures. For abelian groups, we implement a finite-model counterexample
checker. It evaluates each candidate over cyclic groups
$\mathbb{Z}_2,\ldots,\mathbb{Z}_9$ and the direct products
$\mathbb{Z}_2^2$, $\mathbb{Z}_2\times\mathbb{Z}_4$,
$\mathbb{Z}_2^3$, and $\mathbb{Z}_3^2$. For each model, we enumerate
variable assignments and reject a candidate if its hypotheses hold
but its conclusion fails. We skip models requiring more than
500,000 group-variable assignments. This is a refutation filter:
surviving candidates are not certified as theorems and must still
be proved in Peano. Candidates that survive filtering are then eligible for Peano proof
search. Only successful Peano searches supply the proof traces and
search costs used for selection and training.

\paragraph{Statement deduplication.}
\label{app:statement-deduplication}
Across all three domains, we keep only one copy of each repeated statement within a candidate pool, even if it appears in several generation rounds. We standardize variable names before comparing statements, so copies that differ only in their variable names are treated as duplicates. These checks remove syntactic duplicates, obviously not all logically equivalent statements.

\paragraph{Perturbation pool construction.} 
We start from seed statements mentioned above (refer~\ref{app:generation-seeds}) for all the three domains. For each input statement, we enumerate applicable edits and
sample generations. We repeat this process for five rounds,
using the preceding round's well-formed candidates as inputs to the next
round. We cap expanded inputs at 5,000 from the fourth round in propositional
logic and the third round in arithmetic and groups,
when subsampling is necessary. Intermediate seeds need not be
proved. We remove repeated statements within and across rounds as described
in Appendix~\ref{app:statement-deduplication}. The five rounds produce $2,667,475$, $556,312$, and $1,027,027$ saved
candidate records in logic, arithmetic, and groups, respectively. These totals
sum the per-round outputs before cross-round deduplication and final
filtering; they are not counts of globally distinct, well-formed statements.

Table~\ref{tab:generation-rounds} reports the candidate counts for
each of the five perturbation rounds. These counts include repeated
statements across rounds and candidates later discarded by the
well-formedness and oracle checks.

Before proof collection, candidates must pass Peano's well-formedness
check and the \hyperref[app:oracle-filtering]{oracle filtering procedure}
described above. To limit proof-search cost, we cap each (round, primary seed ancestor)
stratum at 200 candidates in logic and 1,500 in groups, sampling with a fixed seed.
The primary ancestor is the alphabetically first seed among a candidate's
recorded seed ancestors. We attempt all filtered arithmetic candidates.
These filters and caps precede the selection methods studied below and are
shared across methods using the same perturbation pool. Only candidates
subsequently proved in Peano provide the proof traces used for training
(Section~\ref{sec:methods-search}).

\paragraph{Minimo pool construction.} 
We collect Minimo conjectures from saved self-play runs
(Section~\ref{sec:background}). We use generations across
five iterations having batches of 200 statements each. From the collected statements, we remove repeated statements (Appendix~\ref{app:statement-deduplication}), and check well-formedness in Peano. This go through the same oracle filtering step for efficiency purposes \hyperref[app:oracle-filtering]{above}.
We submit all remaining candidates to best-first search with the
starting prover, regardless of whether they were proved during the
original Minimo run. Only statements proved by this search supply
training proofs. 

Table~\ref{tab:candidate-pools} summarizes the candidate pools.
``Filtered'' counts candidates remaining after removing duplicate
statements, checking well-formedness in Peano, and applying the
Z3 checks for logic and arithmetic or finite-group counterexample
checks for groups, as described above. ``Attempted'' counts candidates
submitted to Peano proof search after the sampling step.
``Proved'' counts successful proof searches.

This gives 5,530 proved perturbations in propositional logic,
8,584 in arithmetic, and 1,427 in abelian groups, compared with
162, 148, and 592 proved Minimo conjectures, respectively.
These proved statements form the pools from which training data
are selected.



\begin{table}[tbp]
\caption{Saved perturbation candidates generated each round, before
deduplication and filtering.}
\label{tab:generation-rounds}
\centering
\begin{tabular}{lrrr}
\hline
Round & Propositional logic & Arithmetic & Abelian groups \\
\hline
1 & 1,468 & 134 & 195 \\
2 & 52,201 & 2,842 & 7,313 \\
3 & 1,871,928 & 57,703 & 224,591 \\
4 & 366,115 & 218,118 & 379,802 \\
5 & 375,763 & 277,515 & 415,126 \\
\hline
Sum & 2,667,475 & 556,312 & 1,027,027 \\
\hline
\end{tabular}
\end{table}

\begin{table}[tbp]
\caption{Candidate pools before training-data selection. Filtered counts are
after deduplication and filters described in
Section~\ref{app:oracle-filtering}. Attempted candidates are the ones sampled for the proof search.}
\label{tab:candidate-pools}
\centering
\begin{tabular}{llrrr}
\hline
Domain & Source & Filtered & Attempted & Proved \\
\hline
Propositional logic & Perturbations & 795,258 & 10,861 & 5,530 \\
 & Minimo & 184 & 184 & 162 \\
Arithmetic & Perturbations & 19,356 & 19,356 & 8,584 \\
 & Minimo & 783 & 783 & 148 \\
Abelian groups & Perturbations & 52,266 & 17,071 & 1,427 \\
 & Minimo & 776 & 776 & 592 \\
\hline
\end{tabular}
\end{table}

\section{Best-First Proof Search}
\label{app:bestfirst-search}

\paragraph{Policy scoring Details.}
\label{app:policy-scoring}
For each legal action $a$ at state $s$, we give the model the input:
\begin{verbatim}
S: <proof state>
A: <legal action>
???
\end{verbatim}
The proof state contains the local context and current goal.
During training, this input is followed by Y for the action taken
in the recorded proof, or N for another legal action.

Let $z_Y(s,a)$ and $z_N(s,a)$ denote the model's next-character
logits for these two labels. We compute an action score
\[
q(s,a)=
\frac{\exp(z_Y(s,a))}
{\exp(z_Y(s,a))+\exp(z_N(s,a))}.
\]
We then normalize across the legal actions $\mathcal{A}(s)$:
\[
\pi(a\mid s)=
\frac{q(s,a)}{\sum_{a'\in\mathcal{A}(s)}q(s,a')}.
\]
Greedy rollouts choose the action with the largest probability,
while sampled rollouts draw from this distribution at temperature 1.
BFS assigns each partial proof the cumulative priority
\[
g=\sum_t \log\pi(a_t\mid s_t)
\]
and expands the highest-priority partial proof next.
This priority is computed from the policy probabilities, not from
a separate learned value function.

Algorithm~\ref{alg:bestfirst} maintains a frontier of partial proofs, each
containing an ordered list of open subgoals and its action history. Here
$\Vert$ denotes sequence concatenation. The optional action cap is disabled
when $A_{\max}=0$. The pseudocode shows the pop-budget logic; searches also
stop at the configured time limit.

\begin{algorithm}[tbp]
\caption{Policy-guided best-first proof search}
\label{alg:bestfirst}
\begin{algorithmic}[1]
\Require policy $\pi$, initial state $s_0$, pop budget $B$
\Require optional action cap $A_{\max}$
\Ensure a solving action sequence, or \textsc{Unsolved}
\State $\textit{frontier} \gets$ max-priority queue keyed by $g$
\State push $(g{=}0,\ \textit{subgoals}{=}[s_0],\ \textit{acts}{=}[\,])$ onto $\textit{frontier}$
\State $\textit{pops} \gets 0$
\While{$\textit{frontier}\neq\emptyset$ \textbf{and} $\textit{pops} < B$}
  \State $(g,\ \textit{subgoals},\ \textit{acts}) \gets \Call{PopMax}{\textit{frontier}}$
  \State $\textit{pops} \gets \textit{pops}+1$
  \State $\textit{legal} \gets \Call{LegalActions}{\textit{subgoals}[0]}$
  \If{$\textit{legal}=\emptyset$ \textbf{or} ($A_{\max}{>}0$ \textbf{and} $|\textit{legal}|{>}A_{\max}$)}
		\State \textbf{continue}
  \EndIf
  \State $\textit{scores} \gets \pi(\textit{subgoals}[0],\ \textit{legal})$
  \State $\log\pi \gets \log\big(\textit{scores}/\!\sum \textit{scores}\big)$
  \For{each action $a_i \in \textit{legal}$}
	  \State $\textit{spawned} \gets \Call{Expand}{\textit{subgoals}[0],\ a_i}$
	  \State $\textit{subgoals}' \gets \textit{spawned}\,\Vert\,\textit{subgoals}[1{:}]$
	  \If{$\textit{subgoals}'=\emptyset$}
		  \State \Return $\textit{acts}\,\Vert\,[a_i]$
	  \EndIf
	  \State push $(g+\log\pi_i,\ \textit{subgoals}',\ \textit{acts}\,\Vert\,[a_i])$ onto $\textit{frontier}$
  \EndFor
\EndWhile
\State \Return \textsc{Unsolved}
\end{algorithmic}
\end{algorithm}

\section{Policy Rollout Search}
\label{app:rollout-search}

Algorithm~\ref{alg:rollout} first runs a greedy trajectory, then up to $n$
sampled trajectories, stopping at the first success. Each attempt starts
from a fresh copy of the initial state. The queue contains only the open
subgoals of the current trajectory, not alternative partial proofs.
Executing an action replaces the focused subgoal with its resulting
subgoals; the attempt succeeds when none remain. Here $\pi(a\mid s)$ is
the policy distribution over legal actions, and $\Vert$ denotes sequence
concatenation. Sampled actions use
$\pi_{\tau}(a\mid s)\propto\pi(a\mid s)^{1/\tau}$.

The reported evaluations use $n=16$, $D=60$, $\tau=1$, and a single
600-second time budget shared by all attempts. Deadline checks occur
between attempts and at the beginning of each action step; an in-progress
enumeration, scoring, or execution operation can therefore exceed the time
limit. The pseudocode omits exception handling: the implementation abandons
an attempt if action enumeration fails, and skips an action whose execution
fails, choosing again among the remaining actions at that state. The
optional legal-action cap is disabled in these evaluations.

\begin{algorithm}[tbp]
\caption{Policy rollout search}
\label{alg:rollout}
\begin{algorithmic}[1]
\Require policy $\pi$, initial state $s_0$, sampled attempts $n$, action limit $D$
\Require temperature $\tau$, shared time budget $T$
\Ensure a solving action sequence, or \textsc{Unsolved}
\State $\textit{deadline}\gets\Call{Time}{}+T$
\State $\textit{result}\gets\Call{Rollout}{s_0,\textsc{Greedy},D,\tau,\textit{deadline}}$
\If{$\textit{result}$ is solved} \State \Return $\textit{result}$ \EndIf
\For{$j=1,\ldots,n$}
  \If{$\Call{Time}{}>\textit{deadline}$} \State \textbf{break} \EndIf
  \State $\textit{result}\gets\Call{Rollout}{s_0,\textsc{Sample},D,\tau,\textit{deadline}}$
  \If{$\textit{result}$ is solved} \State \Return $\textit{result}$ \EndIf
\EndFor
\State \Return \textsc{Unsolved}
\Statex
\Function{Rollout}{$s_0,\textit{mode},D,\tau,\textit{deadline}$}
  \State $\textit{queue}\gets[\Call{Clone}{s_0}]$; $\textit{acts}\gets[\,]$
  \For{$\textit{step}=1,\ldots,D$}
    \If{$\Call{Time}{}>\textit{deadline}$} \State \Return \textsc{Timeout} \EndIf
    \If{$\textit{queue}=\emptyset$} \State \Return $(\textsc{Solved},\textit{acts})$ \EndIf
    \State $s\gets\textit{queue}[0]$; $\textit{legal}\gets\Call{LegalActions}{s}$
    \If{$\textit{legal}=\emptyset$} \State \Return \textsc{Dead} \EndIf
    \If{$\textit{mode}=\textsc{Greedy}$}
      \State $a\gets\arg\max_{a'\in\textit{legal}}\pi(a'\mid s)$
    \Else
      \State sample $a\sim\pi_{\tau}(\cdot\mid s)$ over $\textit{legal}$
    \EndIf
    \State $\textit{spawned}\gets\Call{Expand}{s,a}$
    \State $\textit{queue}\gets\textit{spawned}\,\Vert\,\textit{queue}[1{:}]$
    \State $\textit{acts}\gets\textit{acts}\,\Vert\,[a]$
  \EndFor
  \If{$\textit{queue}=\emptyset$} \State \Return $(\textsc{Solved},\textit{acts})$ \EndIf
  \State \Return \textsc{MaxDepth}
\EndFunction
\end{algorithmic}
\end{algorithm}

\section{Conjecture Selection Details}
\label{app:selection-details}

\paragraph{Statement representation and scores.}
The selection tokenizer separates each parenthesis and square bracket from
the surrounding text, then splits on whitespace. Variable names, operators,
type names, and delimiters therefore contribute to both the token distance
and the statement length. These tokens are distinct from the raw character
IDs used by the prover's language model. Distances are computed
with unit-cost Levenshtein distance. Hardness values are saved best-first
queue-removal counts from the starting-prover collection; unsolved
candidates are simply not selected. The HN implementation and stores the log-hardness values and pairwise ratios. Hard/length instead uses
the raw count $b(c)$ divided by token length.

\paragraph{Promotion procedure.}
Algorithm~\ref{alg:hn-selection} summarizes the HN selection procedure
using the score defined in Equation~\ref{eq:hn-score}.

\begin{algorithm}[tbp]
\caption{Hard Neighbours selection on a fixed proved pool}
\label{alg:hn-selection}
\begin{algorithmic}[1]
\Require proved candidates $\mathcal{C}$, proved seed references $R_1$
\Require search costs $b$, token distance $d$, batch cap $m$, round cap $T$
\Ensure promoted candidate set $\mathcal{P}$
\State $\mathcal{U}\gets\mathcal{C}\setminus R_1$; $\mathcal{P}\gets\emptyset$; $R\gets R_1$
\For{$t=1,\ldots,T$}
  \State $\mathcal{E}\gets\{c\in\mathcal{U}:\exists r\in R,\ b(r)<b(c)\}$
  \If{$\mathcal{E}=\emptyset$}
    \State \textbf{break}
  \EndIf
  \State Compute $\operatorname{HN}(c;R)$ for each $c\in\mathcal{E}$ using Equation~\ref{eq:hn-score}
  \State $\mathcal{B}\gets$ the $\min\{m,|\mathcal{E}|\}$ highest-scoring candidates
  \State $\mathcal{P}\gets\mathcal{P}\cup\mathcal{B}$; $\mathcal{U}\gets\mathcal{U}\setminus\mathcal{B}$
  \State $R\gets\mathcal{B}$
\EndFor
\State \Return $\mathcal{P}$
\end{algorithmic}
\end{algorithm}

\paragraph{Settings for prover improvement.}
Table~\ref{tab:hn-promotion-settings} reports the HN traversals supplying the
finetuning datasets. The propositional run uses 13 solved seed statements
as references, Arithmetic and
groups each use five references. All three traversals stop because no remaining
candidate has an easier reference in the latest batch, before reaching
their round cap. Promoted counts exclude the initial seeds and precede
subsampling to the training-example budget. These settings describe the
prover-improvement experiment.

\begin{table}[tbp]
\caption{HN promotion settings and resulting candidate sets for prover
improvement. Rounds counts completed promotion rounds.}
\label{tab:hn-promotion-settings}
\centering
\begin{tabular}{lrrrrr}
\hline
Domain & Seeds & Batch cap & Round cap & Rounds & Promoted \\
\hline
Propositional logic & 13 & 20 & 30 & 7 & 140 \\
Arithmetic & 5 & 20 & 30 & 6 & 114 \\
Abelian groups & 5 & 100 & 60 & 6 & 546 \\
\hline
\end{tabular}
\end{table}

\paragraph{From candidate sets to training datasets.}
\label{app:training-examples}
Each successful proof contributes labeled state--action training
examples. At each state visited in the proof, we pair the state
with every legal action. The action taken in the recorded proof
receives label Y, and the alternatives receive label N.
Each example has the form:
\begin{verbatim}
S: <proof state>
A: <legal action>
???<label>
\end{verbatim}
The proof state contains the local context and current goal.
An N label indicates that the action was not taken in the recorded
proof, not that it is invalid or cannot lead to another proof.

We combine the examples from selected proofs and deduplicate using exact string match. We include all examples from
each proof and stop before adding the next proof would exceed
the training-example budget. 

Random takes proved perturbations in random order. HN samples the conjectures from the pool of the conjectures selected by its promotion procedure. Hardest, Hard/length, and Shortest follow their respective rankings.
We shuffle the resulting training examples before finetuning,
using three seeds.

\paragraph{Finetuning setup.}
\label{app:finetuning}
All finetuning runs start from the same initial prover checkpoint.
We train for 100 epochs using AdamW with a learning rate of
$10^{-4}$, weight decay of $0.01$, and batches of 64 training
examples. We reshuffle the examples at the start of each epoch.
The objective is next-character cross-entropy over the complete
labeled state--action strings, including the Y/N labels, with
padding excluded from the loss.

\paragraph{Compute resources.}
All experiments were conducted using a pool of 12 NVIDIA A100
GPUs, each with 80\,GB of GPU memory. Proof search was run with
six parallel workers per GPU across all experiments.

\subsection{Training Dataset Sizes}
\label{app:training-dataset-sizes}

Tables~\ref{tab:training-sizes-prop}--\ref{tab:training-sizes-groups}
report the final datasets used for prover finetuning, separately for
data-selection and shuffling seeds 42, 43, and 44. Conjecture counts refer
to whole statements retained after budget matching. Training examples are distinct policy-example
strings after deduplication within each dataset; these counts are not
proof lengths or numbers of gradient updates. The example-count targets
are 1,800 in propositional logic, 3,020 in arithmetic, and 13,204 in groups.

Minimo is the learned-generation baseline; the other five methods select
from the perturbation pool. All three seeds are shown. The tables describe the prover-improvement experiment.

\begin{table}[tbp]
\caption{Propositional-logic finetuning datasets. The target is 1,800
training examples. Conj. denotes selected conjectures.}
\label{tab:training-sizes-prop}
\centering
\begin{tabular}{lrrrrrr}
\hline
 & \multicolumn{2}{c}{Seed 42} & \multicolumn{2}{c}{Seed 43} & \multicolumn{2}{c}{Seed 44} \\
Method & Conj. & Examples & Conj. & Examples & Conj. & Examples \\
\hline
Minimo & 162 & 1,800 & 162 & 1,800 & 162 & 1,800 \\
Random & 95 & 1,786 & 98 & 1,797 & 92 & 1,777 \\
HN & 66 & 1,783 & 69 & 1,792 & 67 & 1,785 \\
Hardest & 62 & 1,775 & 62 & 1,775 & 62 & 1,775 \\
Hard/length & 61 & 1,779 & 61 & 1,779 & 61 & 1,779 \\
Shortest & 149 & 1,799 & 149 & 1,799 & 149 & 1,799 \\
\hline
\end{tabular}
\end{table}

\begin{table}[tbp]
\caption{Natural-number multiplication finetuning datasets. The target is
3,020 training examples. Conj. denotes selected conjectures.}
\label{tab:training-sizes-natmul}
\centering
\begin{tabular}{lrrrrrr}
\hline
 & \multicolumn{2}{c}{Seed 42} & \multicolumn{2}{c}{Seed 43} & \multicolumn{2}{c}{Seed 44} \\
Method & Conj. & Examples & Conj. & Examples & Conj. & Examples \\
\hline
Minimo & 148 & 3,020 & 148 & 3,020 & 148 & 3,020 \\
Random & 159 & 3,009 & 156 & 3,013 & 164 & 3,009 \\
HN & 96 & 2,996 & 96 & 2,996 & 94 & 2,996 \\
Hardest & 96 & 2,991 & 96 & 2,991 & 96 & 2,991 \\
Hard/length & 98 & 3,014 & 98 & 3,014 & 98 & 3,014 \\
Shortest & 298 & 3,016 & 298 & 3,016 & 298 & 3,016 \\
\hline
\end{tabular}
\end{table}

\begin{table}[tbp]
\caption{Abelian-group finetuning datasets. The target is 13,204 training
examples. Conj. denotes selected conjectures.}
\label{tab:training-sizes-groups}
\centering
\begin{tabular}{lrrrrrr}
\hline
 & \multicolumn{2}{c}{Seed 42} & \multicolumn{2}{c}{Seed 43} & \multicolumn{2}{c}{Seed 44} \\
Method & Conj. & Examples & Conj. & Examples & Conj. & Examples \\
\hline
Minimo & 592 & 13,204 & 592 & 13,204 & 592 & 13,204 \\
Random & 556 & 13,195 & 542 & 13,183 & 558 & 13,189 \\
HN & 475 & 13,179 & 473 & 13,182 & 473 & 13,180 \\
Hardest & 466 & 13,199 & 466 & 13,199 & 466 & 13,199 \\
Hard/length & 466 & 13,194 & 466 & 13,194 & 466 & 13,194 \\
Shortest & 562 & 13,174 & 562 & 13,174 & 562 & 13,174 \\
\hline
\end{tabular}
\end{table}

\clearpage
\subsection{Benchmark-Theorem Recovery Pools}
\label{app:recovery-pools}

\begin{table}[H]
\caption{Original proved perturbation and Minimo source-pool sizes for benchmark-theorem recovery. Gold counts
evaluated benchmark theorems proved by the starting prover.}
\label{tab:recovery-pools}
\medskip
\centering
\begin{tabular}{lrrrr}
\hline
Domain & Perturbation & Gold & Minimo & Total \\
\hline
Propositional logic & 5,530 & 13 & 162 & 5,705 \\
Arithmetic & 8,584 & 22 & 148 & 8,754 \\
Abelian groups & 1,427 & 9 & 592 & 2,028 \\
\hline
\end{tabular}
\end{table}

\begin{table}[H]
\caption{Base-prover benchmark-theorem recovery using the HN settings from
the corresponding prover-improvement experiment. Entries give the percentage of available Gold or
Minimo statements selected, rounded to one decimal place. Random gives the expected percentage
under uniform sampling without replacement.}
\label{tab:recovery-results}
\medskip
\centering
\begin{tabular}{lrr|rr|rr}
\hline
& \multicolumn{2}{c|}{Logic}
& \multicolumn{2}{c|}{Arithmetic}
& \multicolumn{2}{c}{Groups} \\
Method & Gold & Minimo & Gold & Minimo & Gold & Minimo \\

\hline
HN & 46.2 & 1.2 & 29.6 & 4.2 & 33.3 & 3.4 \\
Hardest & 0.0 & 1.9 & 7.4 & 3.5 & 33.3 & 1.4 \\
Hard/length & 7.7 & 5.6 & 22.2 & 3.5 & 33.3 & 2.6 \\
Shortest & 38.5 & 46.3 & 25.9 & 34.5 & 66.7 & 39.9 \\
Random (expected) & 2.5 & 2.5 & 1.3 & 1.3 & 22.3 & 22.3 \\
\hline
\end{tabular}
\end{table}

\clearpage
\section{Evaluation Benchmarks}
\label{app:benchmark-levels}

Table~\ref{tab:evaluation-benchmarks} describes the reasoning involved
at each benchmark level, using the same level numbers as the results
figures. In logic, the levels distinguish basic rule use, constructive
reasoning, and classical reasoning. Arithmetic separates rewriting
from induction, while group problems vary in rewrite depth, inverse
manipulation, and use of equality hypotheses.

\begin{table}[H]
\caption{Benchmark levels used to evaluate prover improvement.
The benchmarks contain 80 problems in propositional logic, 120 in
natural-number multiplication, and 59 in abelian groups.}
\label{tab:evaluation-benchmarks}
\medskip
\centering
\begin{tabular}{lrp{0.70\linewidth}}
\hline
Level & Problems & Main reasoning requirements \\
\hline
\multicolumn{3}{l}{\textbf{Propositional logic}} \\
L1 & 4 & Basic implication and negation \\
L2 & 13 & Short compositions of logical rules and equivalences \\
L3 & 29 & Multi-step constructive reasoning and case analysis \\
L4 & 14 & Classical reasoning and double-negation elimination \\
L5 & 11 & Composite classical equivalences and transformations \\
L6 & 9 & Nested equivalences and multi-premise reasoning \\
\hline
\multicolumn{3}{l}{\textbf{Natural-number multiplication}} \\
L1 & 20 & Short rewrite chains and congruence \\
L2 & 30 & Equality chains and substitution using hypotheses \\
L3 & 30 & One-variable induction \\
L4 & 25 & Longer composite rewrites without induction \\
L5 & 15 & Multi-variable induction and general arithmetic laws \\
\hline
\multicolumn{3}{l}{\textbf{Abelian groups}} \\
L1 & 16 & Short associativity, commutativity, and identity rewrites \\
L2 & 15 & Inverse manipulation and inverse identities \\
L3 & 10 & Cancellation and reasoning from equality hypotheses \\
L4 & 10 & Multi-variable rearrangements and inverse combinations \\
L5 & 8 & Longer composite identities and equation solving \\
\hline
\end{tabular}
\end{table}

\clearpage
\section{Overall Solve Rates and Coverage}
\label{app:overall-solve-summary}

Table~\ref{tab:overall-solve-summary} provides the numerical summaries
corresponding to the peak and coverage bars. For each trained method,
peak is the maximum over evaluated checkpoints of the mean solve rate
across sampling seeds 42, 43, and 44. Coverage is computed by taking the
union of solved problems across checkpoints within each seed, then
averaging the resulting solve rates across seeds. It is not the solve
rate of a single checkpoint. Peak epochs may differ between methods
and search procedures; these are retrospective summaries, not
validation-selected checkpoint results.

The evaluated epochs are $\{5,10,20,30,60,100\}$ for propositional logic
and abelian groups, and $\{10,20,30,60,100\}$ for arithmetic. Base denotes
the starting prover, evaluated once per domain and search procedure:
its entry in the Peak column is its solve rate, not a checkpoint maximum
or a three-seed average. Coverage is not applicable to Base and is shown
as a dash. Minimo is the learned-generation baseline; the other methods
select from the perturbation pool.

\begin{table}[tbp]
\caption{Overall solve rates and coverage (\%) for every method under
both search procedures. Random outperforms Minimo in all three
domains under best-first search; under rollouts, Minimo leads only
in arithmetic. The best selection method depends on the domain,
search procedure, and metric. No selection method exceeds Random's
peak solve rate in arithmetic under BFS.
Peak is the maximum over evaluated checkpoints of the three-seed
mean; coverage is the percentage of problems solved at any checkpoint
within each seed, averaged over seeds
(Section~\ref{sec:evaluation-metrics}). Base is the starting prover
evaluated once. Values are rounded to one decimal place.
Bold marks the column maximum within each search block, including
ties. Rollouts use a greedy attempt followed by up to 16 sampled
attempts.}
\label{tab:overall-solve-summary}
\centering
\begin{tabular}{lrrrrrr}
\hline
 & \multicolumn{2}{c}{Logic (80)} & \multicolumn{2}{c}{Arithmetic (120)} & \multicolumn{2}{c}{Groups (59)} \\
Method & Peak & Coverage & Peak & Coverage & Peak & Coverage \\
\hline
\multicolumn{7}{l}{\textbf{Best-first search}} \\
Base & 16.3 & -- & 18.3 & -- & 15.3 & -- \\
Minimo & 46.7 & 50.4 & 46.7 & 51.9 & 23.2 & 26.0 \\
Random & 54.6 & 58.8 & \textbf{55.6} & 57.8 & 28.8 & 30.5 \\
HN & \textbf{60.0} & \textbf{66.3} & 55.3 & \textbf{58.1} & 30.5 & 31.6 \\
Hardest & 57.9 & 63.8 & \textbf{55.6} & 57.8 & 29.9 & 31.6 \\
Hard/length & 57.5 & 61.3 & 55.3 & 57.8 & \textbf{31.6} & \textbf{32.8} \\
Shortest & 55.4 & 59.6 & 52.8 & 57.2 & 31.1 & 32.2 \\
\hline
\multicolumn{7}{l}{\textbf{Policy rollout search}} \\
Base & 0.0 & -- & 20.8 & -- & 13.6 & -- \\
Minimo & 32.9 & 37.9 & \textbf{50.3} & \textbf{60.8} & 21.5 & 31.1 \\
Random & 45.8 & 50.0 & 47.5 & 54.4 & 22.6 & 31.6 \\
HN & 48.3 & 55.8 & 48.1 & 55.3 & \textbf{28.8} & \textbf{33.9} \\
Hardest & \textbf{50.4} & 54.6 & 46.7 & 56.9 & 27.7 & \textbf{33.9} \\
Hard/length & 47.9 & 55.4 & 48.1 & 55.3 & 23.7 & 30.5 \\
Shortest & 50.0 & \textbf{56.3} & 48.9 & 53.3 & 26.6 & 31.6 \\
\hline
\end{tabular}
\end{table}

\clearpage
\subsection{Level-Wise BFS and Overall Rollout Results}

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/bfs_level_bars.pdf}
\caption{Level-wise best-first-search performance. Each panel show propositional
logic, arithmetic, and abelian groups; $n$ is the number of problems in each
level. Colored bars show the maximum over checkpoints of the three-seed
mean solve rate within that level. Gold extensions indicate coverage, computed
by taking the union across checkpoints within each seed and then averaging.
A gray bar represents all methods have the same performance; a missing bar has value zero.}
\label{fig:bfs-level-comparison}
\end{figure}

\begin{figure}[!htbp]
\centering
\setlength{\abovecaptionskip}{2pt}
\includegraphics[width=\linewidth,trim=0 6bp 0 0,clip]{figures/rollout_peak_bars.pdf}
\par\nointerlineskip
\caption{Overall rollout performance, including Base, Minimo, and all
five perturbation selection methods. Each problem receives a greedy
attempt followed by up to 16 sampled attempts. For trained methods, paired bars show peak solve rate (dark, left)
and coverage (light, right): the maximum checkpoint-wise three-seed mean
and mean within-seed coverage across checkpoints, respectively.
Base is a single gray bar showing the starting prover's solve rate.}
\label{fig:rollout-comparison}
\end{figure}

\clearpage
\section{Search-Effort Curves}
\label{app:search-effort}

The following figures show all six training methods at every evaluated
checkpoint, separately for the 80 propositional-logic, 120 arithmetic,
and 59 abelian-group problems. Lines are means across sampling seeds
42, 43, and 44; shaded bands indicate $\pm1$ sample standard deviation. 

For the cost-based curves, a problem contributes at threshold $x$ only
if its saved search succeeded with recorded cost at most $x$. These are
post-hoc summaries of the completed searches. Best-first
queue removals count partial proofs taken from the frontier. An action
evaluation counts one state--action score:
multiple action scores can be computed in a batch. Rollout evaluation
counts include all attempts preceding the first success. These cost
units are not interchangeable and do not establish equal computational
budgets between search procedures. All curves retain the original
per-problem time limit.

\subsection{Best-First Search: Queue Removals}

Figures~\ref{fig:effort-prop-pops}--\ref{fig:effort-groups-pops}
vary the queue-removal threshold up to 4,000, on logarithmic horizontal
axes. At the right endpoint, each curve reaches that checkpoint's
reported best-first solve rate.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/prop_bfs_pops.pdf}
\caption{Propositional logic: best-first solve rate versus queue removals
per problem, at all six evaluated checkpoints. Lines show three-seed
means and shading shows $\pm1$ sample SD.}
\label{fig:effort-prop-pops}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/natmul_bfs_pops.pdf}
\caption{Arithmetic: best-first solve rate versus queue removals per
problem, at all five evaluated checkpoints. Lines show three-seed means
and shading shows $\pm1$ sample SD.}
\label{fig:effort-natmul-pops}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/groups_bfs_pops.pdf}
\caption{Abelian groups: best-first solve rate versus queue removals per
problem, at all six evaluated checkpoints. Lines show three-seed means
and shading shows $\pm1$ sample SD.}
\label{fig:effort-groups-pops}
\end{figure}

\subsection{Best-First Search: Action Evaluations}

Figures~\ref{fig:effort-prop-bfs-evals}--\ref{fig:effort-groups-bfs-evals}
use the total number of policy action evaluations as the horizontal
axis. This accounts for the varying number of legal actions scored at
each visited state. For each domain, the plotted evaluation range is
shared with the rollout evaluation curves and spans every recorded
successful search.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/prop_bfs_evals.pdf}
\caption{Propositional logic: best-first solve rate versus policy action
evaluations per problem. Lines and bands show the three-seed mean $\pm1$ sample SD.}
\label{fig:effort-prop-bfs-evals}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/natmul_bfs_evals.pdf}
\caption{Arithmetic: best-first solve rate versus policy action
evaluations per problem. Lines and bands show the three-seed mean $\pm1$ sample SD.}
\label{fig:effort-natmul-bfs-evals}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/groups_bfs_evals.pdf}
\caption{Abelian groups: best-first solve rate versus policy action
evaluations per problem. Lines and bands show the three-seed mean $\pm1$ sample SD.}
\label{fig:effort-groups-bfs-evals}
\end{figure}

\subsection{Rollouts: Action Evaluations}

Figures~\ref{fig:effort-prop-ro-evals}--\ref{fig:effort-groups-ro-evals}
count action evaluations over the greedy attempt and all subsequent
sampled attempts through the first success. The horizontal axes are
logarithmic. The 600-second shared deadline and the limit of 60 actions
per attempt still apply.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/prop_rollout_evals.pdf}
\caption{Propositional logic: rollout solve rate versus cumulative
policy action evaluations per problem. Lines show three-seed means;
shading shows $\pm1$ sample SD.}
\label{fig:effort-prop-ro-evals}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/natmul_rollout_evals.pdf}
\caption{Arithmetic: rollout solve rate versus cumulative policy
action evaluations per problem. Lines show three-seed means;
shading shows $\pm1$ sample SD.}
\label{fig:effort-natmul-ro-evals}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/groups_rollout_evals.pdf}
\caption{Abelian groups: rollout solve rate versus cumulative policy
action evaluations per problem. Lines show three-seed means;
shading shows $\pm1$ sample SD.}
\label{fig:effort-groups-ro-evals}
\end{figure}

\subsection{Rollouts: Number of Attempts}

Figures~\ref{fig:effort-prop-attempts}--\ref{fig:effort-groups-attempts}
show success after the greedy attempt and up to $k$ sampled attempts,
for $k=0,\ldots,16$. The point at $k=0$ is greedy-only performance;
$k=16$ reaches the reported rollout solve rate. Searches stop at the
first success or when the shared time budget expires. These curves describe the
saved greedy-first protocol, not unrestricted sampling-only pass@$k$.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/prop_rollout_attempts.pdf}
\caption{Propositional logic: solve rate after a greedy attempt plus
up to $k$ sampled attempts. Lines show three-seed means; shading shows
$\pm1$ sample SD.}
\label{fig:effort-prop-attempts}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/natmul_rollout_attempts.pdf}
\caption{Arithmetic: solve rate after a greedy attempt plus up to $k$
sampled attempts. Lines show three-seed means; shading shows $\pm1$
sample SD.}
\label{fig:effort-natmul-attempts}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/groups_rollout_attempts.pdf}
\caption{Abelian groups: solve rate after a greedy attempt plus up to
$k$ sampled attempts. Lines show three-seed means; shading shows $\pm1$
sample SD.}
\label{fig:effort-groups-attempts}
\end{figure}

\clearpage
\section{Additional Learning and Selection Diagnostics}
\label{app:additional-diagnostics}

\subsection{All-Method Learning Curves}

Figures~\ref{fig:all-learning-prop}--\ref{fig:all-learning-groups}
show all six methods under both search procedures. Dashed curves are
checkpoint solve rates. Solid curves are coverage up to that checkpoint,
computed by forming unions within each seed before averaging. Both
metrics use three-seed means with $\pm1$ sample-SD shading. Coverage is
not the ability of a single checkpoint.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/prop_learning_curves.pdf}
\caption{Propositional-logic learning curves for all methods: best-first
search (left) and rollouts (right). Dashed lines show solve rate, solid
lines show coverage, and shading shows $\pm1$ sample SD.}
\label{fig:all-learning-prop}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/natmul_learning_curves.pdf}
\caption{Arithmetic learning curves for all methods: best-first search
(left) and rollouts (right). Dashed lines show solve rate, solid lines
show coverage, and shading shows $\pm1$ sample SD.}
\label{fig:all-learning-natmul}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/groups_learning_curves.pdf}
\caption{Abelian-group learning curves for all methods: best-first
search (left) and rollouts (right). Dashed lines show solve rate, solid
lines show coverage, and shading shows $\pm1$ sample SD.}
\label{fig:all-learning-groups}
\end{figure}

\subsection{Greedy and Level-Wise Rollout Results}

Figure~\ref{fig:greedy-learning} isolates the first, greedy attempt of
the rollout protocol. Figure~\ref{fig:rollout-levels} complements the
main-text BFS level-wise analysis with rollout results, retaining the
same peak and coverage definitions.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/greedy_learning_curves.pdf}
\caption{Greedy-only solve rates throughout finetuning in the three
domains. Lines are means across three sampling seeds; shading indicates
$\pm1$ sample SD. No sampled attempts contribute to these curves.}
\label{fig:greedy-learning}
\end{figure}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/rollout_level_bars.pdf}
\caption{Level-wise rollout performance. Colored bars show the peak
checkpoint-wise three-seed mean within each level; gold bars indicate mean within-seed coverage.}
\label{fig:rollout-levels}
\end{figure}

\subsection{Returned Proof Lengths}
\label{app:proof-lengths}

Figure~\ref{fig:appendix-proof-lengths} compares BFS and rollout
proof lengths for Minimo, Random, and HN across three seeds and
checkpoints at epochs $\{10,20,30,60,100\}$. For each method, both
searches use the same model checkpoint. At each seed and epoch,
we compare all methods on the same set of problems: those solved
by all three methods under both searches. For each method and
search procedure, we compute the mean proof length on this set,
then average equally across the 15 seed--epoch pairs.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/proof_lengths.pdf}
\caption{Mean returned proof lengths for BFS and rollout on problems
solved by all three displayed methods under both searches, matched
within each seed and checkpoint.}
\label{fig:appendix-proof-lengths}
\end{figure}

\paragraph{A redundant successful rollout.}
For contraposition, $(A\to B)\to(\neg B\to\neg A)$ (benchmark problem
\texttt{L3\_4}), the Minimo seed-42 model at epoch 100 returns an
11-action BFS proof and a 29-action successful sampled rollout.
Table~\ref{tab:contraposition-traces} shows the recorded actions from
the same checkpoint. The first seven and final four actions are
identical. Between them, the rollout repeats the pair
\texttt{a exfalso}, \texttt{=> false.}\ nine times.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrl}
\hline
\textbf{BFS actions} & \textbf{Rollout actions} & \textbf{Recorded action} \\
\hline
1--4 & 1--4 & \texttt{intro.}\ (four times) \\
5 & 5 & \texttt{\detokenize{a not_i}} \\
6 & 6 & \texttt{\detokenize{=> [x -> false].}} \\
7 & 7 & \texttt{intro.} \\
\hline
--- & 8--25 &
\begin{tabular}[t]{@{}l@{}}
\texttt{a exfalso} \\
\texttt{=> false.}
\end{tabular}
\quad (repeat this pair nine times) \\
\hline
8 & 26 & \texttt{c x1} \\
9 & 27 & \texttt{\detokenize{=> (x1 x3).}} \\
10 & 28 & \texttt{\detokenize{c not_e}} \\
11 & 29 & \texttt{\detokenize{=> (not_e x0 x2 p).}} \\
\hline
\end{tabular}
\caption{Contraposition proved by BFS (11 actions) and a successful
sampled rollout (29 actions). The middle block occurs only in the
rollout and contributes 18 redundant actions. Counts refer to the
returned successful traces, not search effort or failed attempts.}
\label{tab:contraposition-traces}
\end{table}

The first four introductions name the propositions \texttt{x} ($A$)
and \texttt{x0} ($B$), and the assumptions \texttt{x1}: $A\to B$ and
\texttt{x2}: $\neg B$. Negation introduction then reduces the goal
$\neg A$ to proving \texttt{false} under an additional assumption
\texttt{x3}: $A$. In the trace, \texttt{a} chooses backward application,
\texttt{c} chooses forward construction, and \texttt{=>} selects an
instantiation.

With the goal already \texttt{false}, each repeated pair applies
ex falso backward with conclusion \texttt{false}, replacing the
obligation to prove false by the same obligation. The logical context
and goal are unchanged after each pair; no contradiction has yet been
derived. The final four actions derive \texttt{p}: $B$ by applying
\texttt{x1} to \texttt{x3}, then combine \texttt{p} with
\texttt{x2}: $\neg B$ to derive false and close the proof.
Removing the 18 repeated actions yields exactly the saved BFS trace.
This example illustrates concrete redundancy, not its prevalence or
an explanation of the arithmetic rollout advantage.

\subsection{Selected-Candidate Overlap}

Figure~\ref{fig:selection-overlap} reports Jaccard overlap,
$J(S_1,S_2)=|S_1\cap S_2|/|S_1\cup S_2|$, between the final selected
conjecture sets. We compute each overlap within a sampling seed and
then average across seeds 42, 43, and 44; we do not pool the seed sets
before computing the ratio. Candidate sets are recovered from their
saved training examples and their sizes checked against selection
metadata. These are statement-set overlaps, not proof-step overlaps
or measures of semantic equivalence. Minimo is omitted because it
uses a different source pool.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/appendix_diagnostics/selection_overlap.pdf}
\caption{Mean within-seed Jaccard overlap of selected conjecture sets.
Rnd denotes Random, Hard denotes Hardest, H/L denotes Hard/length,
and Short denotes Shortest.}
\label{fig:selection-overlap}
\end{figure}

\clearpage
\section{Domain Axioms and a Worked Proof}
\label{app:domain-axioms}

The following listings give the declarations and search annotations used
in the three Peano theory files. They specify the domain vocabulary and
inference rules, not the smaller sets of statements used to seed conjecture
generation. In Peano, \texttt{[X -> Y]} denotes a function type, representing
implication when \texttt{X} and \texttt{Y} are propositions. A named argument,
as in \texttt{[('x : T) -> ...]}, binds a variable of type \texttt{T}.

The \texttt{\#forward} and \texttt{\#backward} annotations govern how rules
are used in search; they are not additional logical axioms. Forward rules
construct facts from the context, while backward rules reduce the current
goal to subgoals. Pattern annotations restrict forward instantiation;
\texttt{infer} and \texttt{subgoal} specify argument roles in backward use.
Introduction of variables and hypotheses, and closure of goals by existing
facts, are provided by the environment.

\subsection{Propositional Logic}

The configured premise set consists of the thirteen named rules below,
from \texttt{and\_i} through \texttt{em}. The excluded-middle rule makes
this a classical propositional theory.

\begin{verbatim}
prop : type.
false : prop.

not : [prop -> prop].
and : [prop -> prop -> prop].
or : [prop -> prop -> prop].
iff : [prop -> prop -> prop].

#backward and_i.
and_i : [('P : prop) -> ('Q : prop) -> 'P -> 'Q -> (and 'P 'Q)].
#forward and_el ('_ : (and 'P 'Q)).
and_el : [('P : prop) -> ('Q : prop) -> (and 'P 'Q) -> 'P].
#forward and_er ('_ : (and 'P 'Q)).
and_er : [('P : prop) -> ('Q : prop) -> (and 'P 'Q) -> 'Q].

#backward or_il.
or_il : [('P : prop) -> ('Q : prop) -> 'P -> (or 'P 'Q)].
#backward or_ir.
or_ir : [('P : prop) -> ('Q : prop) -> 'Q -> (or 'P 'Q)].
#backward or_e infer infer infer infer subgoal subgoal.
or_e : [('P : prop) -> ('Q : prop) -> ('R : prop) ->
   (or 'P 'Q) -> ['P -> 'R] -> ['Q -> 'R] -> 'R].

#backward not_i.
not_i : [('P : prop) -> ['P -> false] -> (not 'P)].
not_e : [('P : prop) -> (not 'P) -> 'P -> false].
#backward exfalso.
exfalso : [false -> ('P : prop) -> 'P].
#backward iff_i.
iff_i : [('P : prop) -> ('Q : prop) -> ['P -> 'Q] ->
    ['Q -> 'P] -> (iff 'P 'Q)].
#forward iff_el ('_ : (iff 'P 'Q)).
iff_el : [('P : prop) -> ('Q : prop) ->
          (iff 'P 'Q) -> ['P -> 'Q]].
#forward iff_er ('_ : (iff 'P 'Q)).
iff_er : [('P : prop) -> ('Q : prop) ->
          (iff 'P 'Q) -> ['Q -> 'P]].
#forward em.
em : [('P : prop) -> (or 'P (not 'P))].
\end{verbatim}

\subsection{Natural-Number Arithmetic with Multiplication}

Here \texttt{z} is zero and \texttt{s} is successor. Addition and
multiplication recurse on their second argument. The rule
\texttt{nat\_ind} supplies induction over natural numbers. Search uses
the five named rules below together with the three built-in equality
rules described in Appendix~\ref{app:equality-rules}.

\begin{verbatim}
= : [('t : type) -> 't -> 't -> prop].
nat : type.
z : nat.
s : [nat -> nat].
+ : [nat -> nat -> nat].
* : [nat -> nat -> nat].

+_z : [('n : nat) -> (= (+ 'n z) 'n)].
+_s : [('n : nat) -> ('m : nat) ->
  (= (+ 'n (s 'm)) (s (+ 'n 'm)))].
*_z : [('n : nat) -> (= (* 'n z) z)].
*_s : [('n : nat) -> ('m : nat) ->
  (= (* 'n (s 'm)) (+ 'n (* 'n 'm)))].

nat_ind : [('p : [nat -> prop]) -> ('p z) ->
      [('n : nat) -> ('p 'n) -> ('p (s 'n))] ->
      [('n : nat) -> ('p 'n)]].

#backward nat_ind.
#forward +_z ((+ 'n z) : nat).
#forward +_s ((+ 'n (s 'm)) : nat).
#forward *_z ((* 'n z) : nat).
#forward *_s ((* 'n (s 'm)) : nat).
\end{verbatim}

\subsection{Abelian Groups}

Here \texttt{op}, \texttt{id}, and \texttt{inv} denote the group
operation, identity, and inverse. The axioms provide associativity,
commutativity, a left identity, and a left inverse. Search uses these
four rules together with the three built-in equality rules.

\begin{verbatim}
= : [('t : type) -> 't -> 't -> prop].
G : type.
op : [G -> G -> G].
id : G.

#forward op_assoc ((op (op 'a 'b) 'c) : G).
op_assoc : [('a : G) -> ('b : G) -> ('c : G) ->
       (= (op (op 'a 'b) 'c) (op 'a (op 'b 'c)))].

#forward op_comm ((op 'a 'b) : G).
op_comm : [('a : G) -> ('b : G) ->
      (= (op 'a 'b) (op 'b 'a))].

#forward id_l.
id_l : [('a : G) -> (= (op id 'a) 'a)].

inv : [G -> G].
#forward inv_l.
inv_l : [('a : G) -> (= (op (inv 'a) 'a) id)].
\end{verbatim}

\subsection{Built-In Equality Rules}
\label{app:equality-rules}

Arithmetic and groups additionally enable \texttt{eq\_refl},
\texttt{eq\_symm}, and \texttt{rewrite}. These are implemented in
Peano rather than declared in the theory files. Reflexivity constructs
$t=t$ for a well-typed term $t$; symmetry obtains $u=t$ from $t=u$;
rewriting substitutes equal terms in a proposition. These operations
provide equality reasoning without separate domain-specific axioms
for transitivity or congruence.

\subsection{Full Proof of Conjunction Commutativity}
\label{app:conjunction-proof}

The example from Section~\ref{sec:background} has statement
\begin{verbatim}
[('A : prop) -> ('B : prop) -> (and 'A 'B) -> (and 'B 'A)]
\end{verbatim}
Introduce arbitrary propositions $A$ and $B$ and assume $h:A\land B$.
Conjunction elimination gives $u:A$ and $v:B$. Conjunction introduction,
with the arguments in the opposite order, then gives $B\land A$:
\[
u := \operatorname{and\_el}(A,B,h),\qquad
v := \operatorname{and\_er}(A,B,h),\qquad
\operatorname{and\_i}(B,A,v,u):B\land A.
\]

In the recorded trace, Peano names $A$, $B$, and $h$ as
\texttt{x}, \texttt{x0}, and \texttt{x1}, respectively. After the
three introductions, the context is
$\{x:\mathsf{prop},x0:\mathsf{prop},x1:x\land x0\}$ and the goal is
$x0\land x$. The five available rule choices are
\texttt{a and\_i}, \texttt{c and\_el}, \texttt{c and\_er},
\texttt{a exfalso}, and \texttt{c em}.

Table~\ref{tab:conjunction-proof-trace} lists all nine actions of the
proof. The prefix \texttt{c} selects a forward construction and
\texttt{a} selects a backward application. Each is followed by a
separate instantiation action, prefixed by \texttt{=>}. Selecting a
rule alone does not change the logical context or goal. At the final
action, the two required conjuncts are already in the context, so no
open goals remain. Thus the trace has nine recorded actions but only
three uses of conjunction rules after the introductions.

\begin{table}[htbp]
\caption{Complete nine-action trace for conjunction commutativity.
The trace was verified in Peano.}
\label{tab:conjunction-proof-trace}
\medskip
\centering
\begin{tabular}{rlp{0.43\linewidth}}
\hline
Step & Recorded action & Effect \\
\hline
1 & \texttt{intro.} & Declare $x:\mathsf{prop}$. \\
2 & \texttt{intro.} & Declare $x0:\mathsf{prop}$. \\
3 & \texttt{intro.} & Assume $x1:x\land x0$. \\
4 & \texttt{c and\_el} & Select left-conjunct elimination. \\
5 & \texttt{=> (and\_el x x0 x1).} & Add a proof of $x$ to the context. \\
6 & \texttt{c and\_er} & Select right-conjunct elimination. \\
7 & \texttt{=> (and\_er x x0 x1).} & Add a proof of $x0$ to the context. \\
8 & \texttt{a and\_i} & Select conjunction introduction. \\
9 & \texttt{=> .} & Close $x0\land x$ using the two extracted facts. \\
\hline
\end{tabular}
\end{table}

\end{document}